%% file: main.tex
\documentclass[11pt]{article}
\ifdefined\pdfmapfile
  \pdfmapfile{+cm.map}
  \pdfmapfile{+cmextra.map}
  \pdfmapfile{+symbols.map}
  \pdfmapfile{+rsfs.map}
\fi
\IfFileExists{newtxtext.sty}{\usepackage[T1]{fontenc}}{\usepackage[OT1]{fontenc}}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\IfFileExists{newtxtext.sty}{
  \usepackage{newtxtext,newtxmath}
}{
  \usepackage{mathptmx}
}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{booktabs,tabularx,array,longtable}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{url}
\usepackage{hyperref}
\usepackage{aliascnt}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{pdflscape}
\usepackage{caption}
\usepackage{float}
\usepackage{hhline}
\usepackage{titlesec}
\usepackage{listings}

\lstdefinestyle{code}{
  basicstyle=\small\ttfamily,
  columns=fullflexible,
  keepspaces=true,
  breaklines=true,
  frame=single,
  numbers=none,
  showstringspaces=false,
  tabsize=2,
  aboveskip=1em,
  belowskip=1em
}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!45!black,
  citecolor=blue!45!black,
  urlcolor=blue!45!black,
  pdftitle={On Dyadic Anchor Streaks, Lambda-Class Records, and Signature Breaks},
  pdfauthor={Karl Frinkle and Behzad Nikzad}
}

\allowdisplaybreaks
\setlist[itemize]{leftmargin=1.5em,itemsep=0.15em,topsep=0.3em}
\setlist[enumerate]{leftmargin=1.8em,itemsep=0.18em,topsep=0.3em}

\newtheorem{theorem}{Theorem}[section]
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}
\newaliascnt{conjecture}{theorem}

\aliascntresetthe{conjecture}
\crefname{conjecture}{conjecture}{conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}

\newcommand{\N}{\mathbb N}
\newcommand{\Nzero}{\mathbb N_0}
\newcommand{\Tset}{\mathcal T}
\newcommand{\Cell}{\mathcal C}
\newcommand{\CR}{\mathrm{CR}}
\newcommand{\DR}{\mathrm{DR}}
\newcommand{\SB}{\mathrm{SB}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\vTwo}{\operatorname{ord}_2}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\cH}{c_H}
\newcommand{\cE}{c_E}
\newcommand{\cO}{c_O}
\newcommand{\clambda}{c_\lambda}
\newcommand{\ME}{M_E}
\newcommand{\DE}{D_E}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\newsavebox\ltmcbox

\def\a{\nobreak\hspace{.10em}}

\newcolumntype{L}[1]{>{\raggedright\let\newline\\\arraybackslash\hspace{0pt}}m{#1}}
\newcolumntype{C}[1]{>{\centering\let\newline\\\arraybackslash\hspace{0pt}}m{#1}}
\newcolumntype{R}[1]{>{\raggedleft\let\newline\\\arraybackslash\hspace{0pt}}m{#1}}

\title{\textbf{On Dyadic Anchor Streaks, $\lambda$-Class Records,\\
and Signature Breaks}\\[0.35em]
}
\author{
Karl Frinkle\thanks{\texttt{kfrinkle@se.edu}}
\and
Behzad Nikzad\thanks{\texttt{behzad.nikzad@tempered.ai}}
}
\date{December 8, 2026 (draft)}

\begin{document}
\maketitle

\begin{abstract}
Let $H(n)$ denote the number of ordinary Collatz operations before the first arrival at $1$, and let $E(n)$ and $O(n)$ count respectively the divisions by two and the odd operations. We define
\[
\lambda(n)=E(n)-2O(n).
\]
For a power of two $2^N$, the associated \emph{dyadic anchor streak} is the initial run of consecutive integers $2^N+1,\,2^N+2,\,\ldots$ having the same height as $2^N+1$. We develop a structural connection among these streaks, the charge $\lambda$, charge-class records and coalescence of Collatz trajectories.

We first give a geometric interpretation of $\lambda$ in terms of movement through dyadic shells. This leads to a formula relating the height of $2^N+m$ to the charge of the offset $m$. When the breaking offset $m$ satisfies $E(m)\le N+1$, it must be the least positive integer attaining its charge. Thus first streak breaks are governed by $\lambda$-class records. We also give a criterion, based on previously attained division counts, that verifies the required bound across a prescribed range of offsets. In addition, we study the first occurrence of attained negative charge classes and relate their least representatives to simultaneous records for odd operations, divisions by two, and total height.

We then examine trajectories after a fixed number of shortcut steps. The resulting data produce repeating patterns across aligned dyadic blocks and describe when trajectories have already coalesced. For terminating sources, two integers eventually become indistinguishable in this process if and only if they have the same charge. This identifies the least representatives of the charge classes and gives a sublinear bound on their number.

Finally, we distinguish the least representative of a charge class from later locations at which that class may reappear among consecutive integers. This produces a limiting set of boundaries between adjacent charge classes and explains why a single charge class may contribute several separated streaks. We give a criterion for these boundaries and show that, in the terminating cases covered by our results, unequal adjacent charges can lead to recurring height differences across larger dyadic anchors. Combined with Said Duran's density-one coalescence result, the limiting boundary set has density zero. Under density-one termination, fixed-length blocks of consecutive equal-height integers have density one. Class records and charge-class boundaries therefore describe two complementary features of the same limiting structure.
\end{abstract}


\input{00Introduction}
\input{01DyadicAnchorStreaks}
\input{02GapBracketsAndRecords}
\input{03RecordHierarchies}
\input{04DyadicTransportAndLambdaBreaks}
\input{05IndividualLambdaClassRecords}
\input{06SignaturesAndLambdaClassRecords}
\input{07StreakBreaksAndDensity}
\input{08Conclusion}
\input{AppendixLambdaBreakCoverage}

\section*{Author Contributions and Acknowledgements}
Karl Frinkle developed the large-scale dyadic-streak computations and the dyadic sieve and ticker-tape viewpoint. Behzad Nikzad developed the gap-bracket formalism and its structural operations. The authors jointly developed the shell-counting interpretation of $\lambda$, the dyadic transport and first-break theory, the indexed $\lambda$-class-record results, and the connections among signatures, class representatives, and streak breaks; checked the mathematical arguments; and prepared the manuscript.

Numerical investigations underlying the motivating examples were performed using supercomputing resources at Southeastern Oklahoma State University and Oral Roberts University. The authors thank Stephen Wheat for making high-performance computing resources available at Oral Roberts University.

\section*{Declaration of Generative AI and AI-Assisted Technologies}
During the development and preparation of this work, the authors used OpenAI's ChatGPT to assist with organization, candidate arguments, code and example generation, and \LaTeX{} consistency. The authors independently checked the arguments, computations, and code used in the manuscript and take full responsibility for its content.

\end{document}

%% file: 00Introduction.tex
\section{Introduction}\label{sec:introduction}

The ordinary Collatz map is
\[
 C(n)=
 \begin{cases}
  n/2,&n\equiv0\pmod2,\\
  3n+1,&n\equiv1\pmod2.
 \end{cases}
\]
For a positive integer whose trajectory reaches $1$, let $E(n)$ count the divisions by two before the first arrival at $1$, and let $O(n)$ count the applications of $3n+1$. We define
\[
 H(n)=E(n)+O(n), \qquad \lambda(n)=E(n)-2O(n).
\]
Thus $H(n)$ is the total number of ordinary Collatz operations before the first arrival at $1$; we call it the \emph{height} of $n$. We call $\lambda(n)$ the \emph{charge}.

It is also convenient to use the shortcut map
\[
 T(n)=
 \begin{cases}
  n/2,&n\equiv0\pmod2,\\
  (3n+1)/2,&n\equiv1\pmod2.
 \end{cases}
\]
Every shortcut step contains one division by two, together with an additional $3n+1$ operation when its input is odd. When a fixed number of shortcut iterates is required after a trajectory first reaches $1$, we extend the terminal orbit through the two-cycle $1\leftrightarrow2$.

Streaks of consecutive integers having a common height were studied by Garner, Gao, LaDue, and others~\cite{Garner1985,Gao1993,LaDue2018}. Of particular interest here are streaks beginning immediately after powers of two. For an exponent $N\ge0$, we take $A=2^N$ as the \emph{dyadic anchor} and express the positive integers following it as
\[
 A+m=2^N+m, \qquad m\ge1.
\]
The integer $m$ is the \emph{offset} from the anchor. The \emph{dyadic anchor streak} is the maximal initial range of offsets $1,2,\ldots,L$ for which
\[
 H(2^N+1)=H(2^N+2)=\cdots=H(2^N+L).
\]
These streaks exhibit a strong arithmetic structure and support efficient large-scale computation~\cite{FrinkleEtAl2025}; their lengths are recorded in OEIS A277109~\cite{OEISA277109}.

A natural question is therefore: \emph{what determines the first offset at which the height changes?} One of the main goals of this paper is to show that, once the relevant offset trajectories have progressed far enough, the answer is governed by the charge $\lambda$.

Our starting point is the residue
\[
 \rho(n)=\frac{2^{E(n)}}{3^{O(n)}n}.
\]
Earlier work proved the bound
\begin{equation}\label{eq:rho-bound-intro}
 1\le \rho(n)<\frac43
\end{equation}
for every terminating first-arrival trajectory~\cite{NikzadFrinkleBagherzadeh2026}. That work also established relationships among integers having prescribed values of $H$, $E$, $O$, and $\lambda$. We use those results here to connect dyadic anchor streaks with charge classes, class records, and coalescence of trajectories.

The first part of this connection comes from the geometry of powers of two. Consider the dyadic intervals
\[
 [2^j,2^{j+1}),
 \qquad j\ge0.
\]
For a terminating trajectory, the charge $\lambda(n)$ can be interpreted through the way the shortcut trajectory moves among these intervals. In particular, the charge records the balance between the starting shell index and the odd shortcut steps that remain within their current shell. A corresponding identity holds for any shortcut path of fixed length, with an additional contribution from the shells containing its endpoints.

This shell interpretation becomes especially useful for translated sources $2^N+m$. For offsets whose trajectories have progressed sufficiently far by shortcut step $N$, the first $N$ shortcut steps separate the power-of-two contribution from the contribution of the offset. The height of $2^N+m$ can then be expressed through the charge of $m$. Consequently, offsets having the same charge produce the same anchored height once the required division-count bound holds.

This observation strongly restricts the first break of a dyadic anchor streak. Suppose that $r_N$ is the first offset for which
\[
 H(2^N+r_N)\ne H(2^N+1).
\]
If the breaking offset satisfies $E(r_N)\le N+1$, then no smaller positive integer can have the same charge as $r_N$. Otherwise the same anchored height would already have appeared at that smaller representative. Thus $r_N$ is the least positive integer attaining the charge $\lambda(r_N)$; in the terminology of class records, it is a $\lambda$-class record. For an a priori search, we also give a criterion based on delay records of the division count $E$ that verifies the bound $E(m)\le N+1$ simultaneously across a prescribed range of offsets.

The charge classes that arise in this way have additional structure. As the permitted number of odd operations increases, new negative charge values may appear. We study the first odd count at which each attained negative charge occurs and show that the least source in that charge class is simultaneously a class record for odd count, division count, and total height at the corresponding values. The same frontier structure identifies least sources associated with endpoints of the form $3^k+1$ and yields restrictions on consecutive drops between negative charge classes.

The second part of the paper approaches the charge classes through trajectory data at a fixed depth. Fix a shortcut depth $t$. For each source, record the number of odd inputs encountered during the first $t$ shortcut steps together with the endpoint after those steps. We call this pair the \emph{finite signature} at depth $t$.

Two sources with the same finite signature have reached the same endpoint after the same number of shortcut steps and have accumulated the same odd-input count. Their future shortcut trajectories therefore coincide. Dyadic transport shows that the pattern of these classes repeats across aligned blocks of length $2^t$, even though the endpoint values themselves change affinely from one block to the next.

As the depth increases, finite-signature classes may merge but cannot split: once two sources have the same signature, they retain equal signatures at every later cut. For terminating sources, two integers eventually enter the same finite-signature class if and only if they have the same complete charge. Among terminating sources, the eventual finite-signature classes are precisely the complete $\lambda$-classes.

This gives another interpretation of the class records. At each depth, retain the least positive source in every finite-signature class. A retained source may later disappear when its class merges with one having a smaller representative. Among terminating sources, those that remain least representatives at every depth are precisely the $\lambda$-class records. Counting these classes gives a power bound on the number of such representatives and consequently shows that the set of $\lambda$-class records has natural density zero.

The least representative of a charge class does not, however, account for every boundary between consecutive pieces of that class. A charge class may appear, be interrupted by another class, and then reappear later. We therefore distinguish the least representative of a class from each later location at which a new consecutive piece of that class begins.

At each depth, mark every offset where the signature changes from the preceding offset. For a fixed adjacent pair, once the two signatures agree they continue to agree at all later depths. Thus the boundary indicator for that pair can disappear as the cut moves forward but can never reappear. This leads to a limiting signature-break set consisting of the adjacent pairs whose signatures remain distinct at every depth. For terminating adjacent sources, a limiting signature break occurs if and only if their complete charges differ.

This distinction separates two related objects. A $\lambda$-class record marks the least positive member of a charge class. A limiting signature break marks the beginning of any consecutive piece of a charge class, including a later return to a class that has already appeared. When the bound required by the dyadic transport theorem holds, the first break of a dyadic anchor streak belongs to the former set, whereas later streak boundaries may belong only to the latter.

The limiting break set is sparse. Said Duran proved that the proportion of adjacent residues having the same coalescence data tends to one as the shortcut depth increases~\cite{SaidDuranGao2026}. In the present setting, this implies that the proportion of depth-$t$ signature breaks tends to zero as $t\to\infty$, and that the limiting signature-break set has density zero. For adjacent terminating integers, equal height always implies equal charge, while equal charge implies equal height apart from the three pairs
\[
 (2,3),\qquad(4,5),\qquad(5,6).
\]
These finitely many exceptions do not affect density statements. Consequently, under density-one termination, for every fixed length $L$, the starting positions of $L$ consecutive terminating sources having one common height have density one. Related existence and synchronization results were also obtained by Said Duran~\cite{SaidDuranGarner2026,SaidDuranWu2026}.

The resulting picture has two complementary levels. Class records identify the first representatives of the limiting charge classes. Signature breaks describe how those same classes are arranged among consecutive integers, including later returns to classes that appeared earlier. Dyadic anchor streaks connect these levels: their first break, under the stated division-count hypothesis, is controlled by a class record, while subsequent height boundaries reflect the broader spatial arrangement of the charge classes.

\subsection{Contributions and Organization}

Section~\ref{sec:dyadic-background} introduces dyadic anchor streaks, fixes the anchor and offset conventions, and records the initial restrictions supplied by the residue bound.

Section~\ref{sec:gap-brackets} develops the gap-bracket description of complete first-arrival trajectories together with the inverse operations used to build such trajectories. It also introduces operation-count cells and class records.

Section~\ref{sec:record-hierarchies} recalls the relationships among the class-record and delay-record families for $H$, $E$, $O$, and $\lambda$. It also develops the division-count envelope used later to verify the required division-count bound across a prescribed range of offsets.

Section~\ref{sec:dyadic-transport} gives the dyadic-shell interpretation of charge and applies the transport formulas of \cite{NikzadFrinkleBagherzadeh2026} to sources of the form $2^N+m$. It develops the division-count criterion and class-representative reduction needed to show that, under the stated hypotheses, a first anchor break is a $\lambda$-class record.

Section~\ref{sec:individual-records} studies attained negative charge classes according to the first odd count at which they occur. It relates their least representatives to simultaneous class records, to sources associated with endpoints of the form $3^k+1$, and to restrictions on successive negative charge values.

Section~\ref{sec:signatures} introduces finite signatures and their least representatives. It identifies the eventual finite-signature classes on terminating sources with the complete charge classes and uses a count of these classes to prove that the $\lambda$-class records have natural density zero.

Section~\ref{sec:streak-breaks} distinguishes least class representatives from the beginnings of consecutive pieces of a class. It studies the limiting signature-break set, gives an adjacent-boundary criterion, and applies Said Duran's coalescence results to obtain density consequences for equal-height streaks.

Finally, Section~\ref{sec:conclusion} summarizes the connections among anchor streaks, charge classes, class records, and coalescence, and records several remaining questions.

%% file: 01DyadicAnchorStreaks.tex
\section{Dyadic Anchor Streaks}\label{sec:dyadic-background}

Before proceeding, we distinguish the integers whose Collatz trajectories reach $1$ in finitely many steps. Quantities defined on a finite path or after a fixed number of shortcut steps require no assumption about their later trajectories. Therefore, we first define $\Tset$ as follows:
\[
 \Tset=\{n\in\N:\text{the Collatz trajectory of $n$ reaches $1$}\}.
\]
Every statement involving the complete values $E(n)$, $O(n)$, $H(n)$, or $\lambda(n)$ assumes that $n\in\Tset$.

Next, we fix an exponent $N\ge0$ and suppose that the anchored source $2^N+1$ terminates, with $h_N=H(2^N+1)$.

\begin{definition}[Dyadic Anchor Streak]
Suppose there is a least integer $r\ge2$ such that all heights
$H(2^N+m)$ for $1\le m\le r$ are defined, the first $r-1$ of them equal $h_N$, and the last differs from $h_N$. Define $r_N=r$ and $S_N=r_N-1$. The consecutive set $\{2^N+1,2^N+2,\ldots,2^N+S_N\}$ is the \emph{dyadic anchor streak}, $r_N$ is its \emph{first breaking offset}, $2^N$ is the \emph{dyadic anchor}, and $m$ is an \emph{offset}.
\end{definition}

For the boundary case $N=0$, the anchor is $1$. Since $H(2)=1$ and $H(3)=7$, one has $S_0=1$, and $r_0=2$. We retain this case in the notation. In arguments that use a positive dyadic exponent, we assume $N\ge1$.

Whenever $r_N$ is defined,
\begin{equation}\label{eq:first-break-characterization}
 H(2^N+m)=h_N \text{ for } 1\le m<r_N, \qquad H(2^N+r_N)\ne h_N.
\end{equation}
OEIS A277109 records $S_N$ using this convention~\cite{OEISA277109}. The distinction between streak length and breaking offset will be important throughout: $r_N=S_N+1$.

\begin{proposition}[A Universal Finite Breaking Bound]
\label{prop:universal-breaking-bound}
Let $N\ge1$, and suppose that the anchored sources through offset $2^N$ have defined heights. Then $r_N$ is defined and $r_N\le2^N$.
\end{proposition}

\begin{proof}
At offset $2^N$, the anchored integer is $2^N+2^N=2^{N+1}$, whose height is $H(2^{N+1})=N+1$.

The first member of the anchored streak, $2^N+1$, is odd and greater than $1$, so $O(2^N+1)\ge1$. The residue identity gives
\[
 2^{E(2^N+1)} = 3^{O(2^N+1)}(2^N+1)\rho(2^N+1).
\]
Since $\rho(2^N+1)\ge1$ and $O(2^N+1)\ge1$, the right-hand side is greater than $2^N$. As a result, $E(2^N+1)\ge N+1$, and therefore $h_N = E(2^N+1)+O(2^N+1) \ge N+2$. Thus $H(2^{N+1})=N+1\ne h_N$. Since all anchored heights through offset $2^N$ are defined, there is a least offset at which the anchored height differs from $h_N$. Hence $r_N$ is defined, and $r_N\le2^N$.
\end{proof}

\begin{definition}[Verified Breaking Bound]
A positive integer $B$ is a \emph{verified breaking bound} for exponent $N$ if all anchored heights through offset $B$ are defined and
\begin{equation}\label{eq:verified-breaking-bound}
 H(2^N+B)\ne H(2^N+1).
\end{equation}
Then $r_N$ is defined and $r_N\le B$. For $N\ge1$, \Cref{prop:universal-breaking-bound} shows that a larger supplied bound may be replaced by $\min(B,2^N)$.
\end{definition}

The preceding definitions isolate a finite range of offsets in which the first break must occur. To study the structure of that range, we recall several consequences of the residue theory developed in \cite{NikzadFrinkleBagherzadeh2026}.

\subsection{What the Residue Bound Already Gives}

For a terminating source,
\begin{equation}\label{eq:residue-identity}
 2^{E(n)}
 =
 3^{O(n)}n\rho(n),
\end{equation}
with
\[
 1\le\rho(n)<\frac43.
\]
Together with the comparison results derived from this bound in
\cite{NikzadFrinkleBagherzadeh2026}, we will use the following facts repeatedly:
\begin{enumerate}
 \item Adjacent terminating integers of equal height have the same values of $E$ and $O$.
 \item Among terminating integers of a fixed height, increasing odd-operation count forces a strict decrease in the starting integer.
 \item The class records and delay records associated with $H$, $E$, $O$, and $\lambda$ satisfy the relationships recalled in \Cref{sec:record-hierarchies}.
\end{enumerate}

The first item shows that a dyadic anchor streak has more structure than constant height alone. Throughout such a streak, the values of $E$ and $O$ are also constant. Conversely, common values of $E$ and $O$ give a common height because $H=E+O$. Thus the first breaking offset is also the first offset at which this common operation-count pair changes.

\begin{example}
Take $N=6$, so the dyadic anchor is $2^6=64$. Direct calculation gives
\[
 H(65)=H(66)=H(67)=27, \quad H(68)=14,
\]
giving $h_6=27$, $S_6=3$, and $r_6=4$. Thus the dyadic anchor streak at exponent $6$ is $65,66,67$, and its first breaking offset is $4$.
\end{example}

This example identifies the break by direct calculation but does not explain its location. The later theory gives a structural reduction.

First, suitable delay-record information can be used to verify $E(m)\le N+1$ for every offset in a prescribed finite range. Under this bound, the dyadic transport formula shows that $H(2^N+m)$ depends on the offset $m$ only through its charge $\lambda(m)$. The range can be organized by charge classes rather than by individual offsets.

Second, within each represented charge class, only its least positive source is relevant to the first-break question. Consequently, once the required bound $E(m)\le N+1$ has been verified, the first breaking offset must be a $\lambda$-class record. The large-exponent example $N=14499$ in \Cref{ex:N14499} illustrates this reduction.

To use this reduction structurally, we need a way to describe the terminating sources that can serve as class representatives and to compare sources having prescribed operation counts. We turn next to gap brackets and the inverse trajectory operations that organize complete first-arrival paths.

%% file: 02GapBracketsAndRecords.tex
\section{Gap Brackets and Trajectory Operations}\label{sec:gap-brackets}

A terminating first-arrival trajectory can be described by recording how many divisions by two occur before the first odd input and between successive odd inputs. This produces a \emph{gap bracket}. The same information can also be read backward: starting from a known terminating tail, one can construct possible earlier odd inputs and determine how their gap lengths are related.

We develop only the portion of the bracket formalism needed in this paper. A more general treatment, including finite cuts and arbitrary tails, appears in Section~1 of \cite{NikzadFrinkleBagherzadeh2026}.

\subsection{Complete First-Arrival Brackets}

\begin{definition}[Complete Gap and Coordinate Brackets]\label{def:complete-brackets}
Let $n\in\Tset$. The \emph{complete gap bracket} and \emph{complete coordinate bracket} of $n$ are
\[
\begin{aligned}
 \operatorname{Gap}_{E(n)}(n)
   &=[g_0,\ldots,g_{O(n)}\mid1]
     =:[\mathbf g]_1,\\
 \operatorname{CBrack}_{E(n)}(n)
   &=\langle\ell_0,\ldots,\ell_{O(n)}\mid1\rangle
     =\langle\boldsymbol\ell(\mathbf g)\rangle_1.
\end{aligned}
\]
Here $\vTwo(x)$ denotes the exponent of $2$ in $x$. The initial gap is $g_0=\vTwo(n)$. If $O(n)>0$, let $x_1,\ldots,x_{O(n)}$ be the odd inputs encountered before the first arrival at $1$. For
$1\le i\le O(n)$, define $g_i=\vTwo(3x_i+1)$.

The cumulative coordinates are
\[
 \ell_i(\mathbf g)=\sum_{j=0}^{i}g_j, \qquad 0\le i\le O(n).
\]
Thus $g_0\ge0$ and $g_i\ge1$ for $i\ge1$. The gaps sum to $E(n)$, and $\ell_{O(n)}=E(n)$. If $O(n)=0$, the complete gap bracket is
\[
 [E(n)\mid1].
\]
\end{definition}

The initial gap records the divisions by two that occur before the first odd input; in particular, an odd source has $g_0=0$. Each later gap records the divisions following one odd operation and preceding the next odd input, or the final arrival at $1$.

\begin{example}[The complete brackets of $5$ and $13$]
For $5$, the first odd operation gives
\[
 3(5)+1=16=2^4,
\]
so
\[
 \operatorname{Gap}_4(5)=[0,4\mid1],
 \qquad
 \operatorname{CBrack}_4(5)=\langle0,4\mid1\rangle.
\]
Thus $E(5)=4$ and  $O(5)=1$.

Similarly, for $13$ one has
\[
 3(13)+1=40=2^3\cdot5,
\]
after which the trajectory follows the complete trajectory of $5$. As a result,
\[
 \operatorname{Gap}_7(13)=[0,3,4\mid1],
 \qquad
 \operatorname{CBrack}_7(13)=\langle0,3,7\mid1\rangle,
\]
giving $E(13)=7$ and $O(13)=2$.

\end{example}

The gap data also determine the affine relation between the source and the terminal value.

\begin{definition}[Bracket Intercept]\label{def:bracket-intercept}
Let $[\mathbf g]_1 = [g_0,\ldots,g_{O(n)}\mid1]$ be the complete gap bracket of $n$, with coordinate bracket $\langle\boldsymbol\ell(\mathbf g)\rangle_1$. Its \emph{intercept} is
\begin{equation}\label{eq:bracket-intercept}
 J([\mathbf g]_1)
 =
 \sum_{i=0}^{O(n)-1}
 3^{O(n)-1-i}2^{\ell_i}.
\end{equation}
For the complete first-arrival bracket of $n$, we also express this value as $J(n)$.
\end{definition}

The associated affine identity is
\begin{equation}\label{eq:bracket-identity}
 2^{E(n)} = 3^{O(n)}n+J(n).
\end{equation}
Equivalently,
\[
 n = \frac{2^{E(n)}-J(n)}{3^{O(n)}}.
\]

A complete first-arrival bracket determines its source. The reverse direction requires more than formal substitution: a proposed bracket represents a terminating first-arrival trajectory only when its inverse construction produces positive integers and the resulting forward trajectory first reaches $1$ at the stated endpoint.

\begin{example}[The complete bracket of $3$]
The first-arrival trajectory is
\[
 3\to10\to5\to16\to8\to4\to2\to1.
\]
Its complete gap and coordinate brackets are
\[
 \operatorname{Gap}_5(3)=[0,1,4\mid1],
 \qquad
 \operatorname{CBrack}_5(3)=\langle0,1,5\mid1\rangle.
\]
Hence $E(3)=5$ and  $O(3)=2$. From \eqref{eq:bracket-intercept}, $J(3)=3\cdot2^0+2^1=5$, and \eqref{eq:bracket-identity} becomes $2^5=3^2(3)+5$.
\end{example}

Complete brackets in this paper stop at the first arrival at $1$. We do not append additional gaps of $2$ corresponding to later passages through the terminal cycle.

The preceding formulas describe a trajectory from its source toward $1$. We will also use the reverse viewpoint. Starting from an odd state on a known terminating tail, we ask which earlier odd inputs can lead to it and how their gap lengths are related.

\subsection{Inverse Odd Branches and the Push Map}

Suppose that $x$ and $y$ are odd and that one odd Collatz operation at $x$, followed by $g$ divisions by two, reaches $y$. Then
\[
 3x+1=2^g y.
\]
We call this portion of the trajectory an \emph{odd block}. Reversing this relation gives the possible odd predecessors of $y$.

\begin{definition}[Inverse Odd Branch]\label{def:inverse-odd-branch}
For an odd positive integer $y$ and an integer $g\ge1$, define
\begin{equation}\label{eq:Bg}
 B_g(y)=\frac{2^g y-1}{3}
\end{equation}
whenever the quotient is a positive integer. Then $B_g(y)$ is an odd predecessor of $y$ satisfying
\[
 3B_g(y)+1=2^g y.
\]

When constructing a complete first-arrival trajectory backward from a known terminating tail, we call the inverse branch \emph{legal} if the resulting predecessor has a forward first-arrival trajectory that passes through $y$ and then follows the prescribed tail to $1$.
\end{definition}

The congruence of $y$ modulo $3$ determines the parity of every allowable gap. Since powers of $2$ alternate between $1$ and $2$ modulo $3$,
\[
\begin{split}
 y\equiv1\pmod3 &\quad\Longrightarrow\quad g\ \text{is even}, \\
 y\equiv2\pmod3 &\quad\Longrightarrow\quad g\ \text{is odd}.
 \end{split}
\]
If $3\mid y$, no inverse odd branch of the form \eqref{eq:Bg} exists.

The smallest candidate gaps of the two parities are represented by
\begin{equation}\label{eq:B1B2}
 B_1(y)=\frac{2y-1}{3},
 \qquad
 B_2(y)=\frac{4y-1}{3},
\end{equation}
whenever the corresponding quotient is integral.

\begin{example}[Two inverse odd branches]
Since $5\equiv2\pmod3$, only odd gap lengths are possible. In particular, $B_1(5)=3$, corresponding to $3\to10\to5$ and the complete bracket $[0,4\mid1]$ of $5$ becomes $[0,1,4\mid1]$ for $3$. Since $7\equiv1\pmod3$, only even gap lengths are possible. Here $B_2(7)=9$, and indeed $3(9)+1=28=2^2\cdot7$.
\end{example}

The inverse predecessors of a fixed odd state are related by a simple forward operation.

\begin{definition}[Push]\label{def:push}
For every odd integer $x>1$, define the \emph{push} map by
\begin{equation}\label{eq:push}
 P(x)=4x+1.
\end{equation}
If $x\in\Tset$ and
\[
 \operatorname{Gap}_{E(x)}(x) = [0,g_1,g_2,\ldots,g_{O(x)}\mid1],
\]
then
\[
 \operatorname{Gap}_{E(x)+2}(P(x)) = [0,g_1+2,g_2,\ldots,g_{O(x)}\mid1].
\]
So $P(x)$ terminates, push preserves the odd-operation count, and $(E,O) \longmapsto (E+2,O)$.
\end{definition}

To see this, note that $3(4x+1)+1=4(3x+1)$, so push adds two divisions to the first odd block while leaving the remainder of the odd trajectory unchanged.

\begin{example}[Push applied to $3$]
The complete bracket of $3$ is $[0,1,4\mid1]$. Since $P(3)=13$, push gives
\[
 [0,1,4\mid1] \longmapsto  [0,3,4\mid1].
\]
Accordingly, $(E,O)(3)=(5,2)$ and $(E,O)(13)=(7,2)$.
\end{example}

Push also relates inverse predecessors having successive allowable gap lengths. Whenever $B_g(y)$ is defined and $B_g(y)>1$,
\begin{equation}\label{eq:push-branch}
 B_{g+2}(y)=P(B_g(y)).
\end{equation}
This is evident from the following algebraic maneuvers:
\[
 B_{g+2}(y) =\frac{2^{g+2}y-1}{3} =4\frac{2^gy-1}{3}+1 =P(B_g(y)).
\]

Consequently, for a fixed $y>1$, the inverse odd branches are generated from the smallest allowable gap by repeated push. If $y\equiv2\pmod3$, every inverse branch has odd gap and is obtained from $B_1(y)$ by repeated application of $P$. If $y\equiv1\pmod3$, every inverse branch has even gap and is obtained from $B_2(y)$ in the same way. At the terminal endpoint $y=1$, the value $B_2(1)=1$ is not a nontrivial first-arrival predecessor; the nontrivial legal branches begin with $B_4(1)=5$ and are then generated by repeated push.

\begin{example}[Push relates successive odd gap lengths]\label{ex:push-branch}
Take $y=5$. Since $5\equiv2\pmod3$, the allowable inverse gaps are odd. The first two are
\[
 B_1(5)=\frac{2(5)-1}{3}=3
\]
and
\[
 B_3(5)=\frac{2^3(5)-1}{3}=13.
\]
On the other hand, $ P(B_1(5)) = P(3) = 4(3)+1 = 13$, so $B_3(5)=P(B_1(5))$.

At the next odd gap,
\[
 B_5(5) = \frac{2^5(5)-1}{3} = 53,
\]
while $P(B_3(5)) = P(13) = 4(13)+1 = 53$. The inverse branches with gaps $1,3,5,\ldots$ are obtained successively by applying the push map.
\end{example}

For nonterminal odd endpoints, the relation \eqref{eq:push-branch} reduces the inverse construction to the two base gap lengths, namely $g=1$ and $g=2$, together with repeated push. At the terminal endpoint $1$, the first nontrivial even-gap branch instead has $g=4$.

\subsection{Class Records and Operation-Count Cells}

Gap brackets and the inverse operations organize complete trajectories, while the aggregate counts $E$ and $O$ extracted from those trajectories determine the height and charge statistics used throughout the paper. We now organize terminating sources in two complementary ways. The first selects the least source attaining a prescribed value of a trajectory statistic. The second groups all sources having the same division and odd-operation counts.

\begin{definition}[Class Record]\label{def:class-record}
Let $X$ be an integer-valued trajectory statistic defined on $\Tset$. A value $v$ is \emph{attained} by $X$ if $X(n)=v$ for some $n\in\Tset$. For each attained value $v$, the corresponding \emph{class record} is
\begin{equation}\label{eq:class-record-general}
 c_X(v) = \min\{n\in\Tset:X(n)=v\}.
\end{equation}
We use $\cH(h)$, $\cE(e)$, $\cO(o)$, and $\clambda(q)$ for the height, division-count, odd-count, and charge class records, respectively. Their sets of class-record sources are denoted $\CR_H$, $\CR_E$, $\CR_O$, and $\CR_\lambda$.
\end{definition}

\begin{example}
The integer $3$ has $(E,O,H,\lambda)=(5,2,7,1)$. It is the least integer of height $7$, so $\cH(7)=3$. It is not the least integer of charge $1$, since $\lambda(2)=1$ and therefore $\clambda(1)=2$. Class-record status depends on the statistic being prescribed.
\end{example}

The pair $(E,O)$ retains more information than either height or charge alone, since $H=E+O$ and $\lambda=E-2O$. This motivates grouping sources by their two operation counts.

\begin{definition}[Operation-Count Cell]\label{def:operation-count-cell}
For nonnegative integers $e$ and $o$, define the \emph{operation-count cell}
\begin{equation}\label{eq:cell}
 \Cell_{e,o} = \{n\in\Tset:E(n)=e,\ O(n)=o\}.
\end{equation}
The cell is \emph{occupied} when it is nonempty. Every member of $\Cell_{e,o}$ has height $h=e+o$ and charge $q=e-2o=h-3o$. At a fixed height $h$, we call $o$ the \emph{odd depth} of the cell. Specifying $h$ and $o$ determines $e=h-o$ and $ q=h-3o$.
\end{definition}

The residue bound from Section~\ref{sec:dyadic-background} imposes a strict order on occupied cells at a fixed height. This is the fixed-height cell ordering proved in
\cite{NikzadFrinkleBagherzadeh2026}: increasing the odd count at fixed height moves the entire occupied cell downward.

For $n\in\Cell_{e,o}$, the residue identity gives
\begin{equation}\label{eq:cell-scale}
 n=\frac{2^e}{3^o\rho(n)}.
\end{equation}
If $h=e+o$ is fixed, then
\[
 n = \frac{2^{h-o}}{3^o\rho(n)} = \frac{2^h}{6^o\rho(n)}.
\]
Thus each additional odd operation contributes a factor of $1/6$, while the residue varies only within $1\le\rho(n)< 4/3$. The factor of $6$ therefore dominates the possible residue variation.

\begin{lemma}[Fixed-Height Cell Separation]\label{lem:cell-separation}
Fix a height $h$. Let $o_2>o_1$, and suppose that both corresponding cells $\Cell_{h-o_1,o_1}$ and $\Cell_{h-o_2,o_2}$ are occupied. Then every member of odd depth $o_2$ is smaller than every member of odd depth $o_1$.
\end{lemma}

\begin{proof}
This is the fixed-height cell ordering of
\cite{NikzadFrinkleBagherzadeh2026}. It also follows directly from the residue identity. Let
\[
 m\in\Cell_{h-o_2,o_2}, \qquad n\in\Cell_{h-o_1,o_1},
\]
and put $d=o_2-o_1\ge1$. Using \eqref{eq:cell-scale},
\[
 \frac{m}{n} = \frac{\rho(n)}{6^d\rho(m)} < \frac{4/3}{6^d} \le \frac29 <1,
\]
giving $m<n$.
\end{proof}

\begin{example}[Several cells at height $7$]
Direct calculation gives
\[
 (E,O)(3)=(5,2),\qquad (E,O)(20)=(6,1),\qquad (E,O)(21)=(6,1),\qquad (E,O)(128)=(7,0).
\]
Note that all four integers have height $7$, with
\[
 3\in\Cell_{5,2},\qquad 20,21\in\Cell_{6,1},\qquad 128\in\Cell_{7,0}.
\]
The occupied odd depths are $2$, $1$, and $0$. By \Cref{lem:cell-separation}, every source in the depth-$2$ cell is smaller than every source in the depth-$1$ cell, and every source in the depth-$1$ cell is smaller than every source in the depth-$0$ cell. In particular, $\cH(7)=3$.
\end{example}

It follows that, at any fixed height, the height-class record lies in the occupied cell of greatest odd depth. This ordering is the bridge from the residue bound to the relationships among the different record families. In the next section, we compare the least sources determined by height, division count, odd count, and charge, and then relate those class records to the corresponding delay records.

%% file: 03RecordHierarchies.tex
\section{Class and Delay Record Hierarchies}\label{sec:record-hierarchies}

The class records introduced in Section~\ref{sec:gap-brackets} select the least source attaining a prescribed value of a trajectory statistic. A different record notion arises when the sources themselves are read in increasing order. As $n$ increases, the values of $H(n)$, $E(n)$, and $O(n)$ occasionally exceed all previously attained values, while the charge $\lambda(n)$ occasionally falls below all previously attained values. These events define the corresponding \emph{delay records}.

The distinction between the two notions is important. A class record is defined by fixing a value of a trajectory statistic and minimizing the source. A delay record is defined by scanning sources in increasing order and recording a new extremum. The two families are closely related, and their relationship will later allow us to control the division counts of every offset in a finite range.

\begin{definition}[Delay Record]\label{def:delay-record}
Let $n\in\Tset$. For $F\in\{H,E,O\}$, the source $n$ is an
$F$-\emph{delay record} if $F(n)>F(m)$ for every $m\in\Tset$ with $m<n$.

The source $n$ is a $\lambda$-\emph{delay record} if $\lambda(n)<\lambda(m)$ for every $m\in\Tset$ with $m<n$.

The corresponding sets of delay-record sources are denoted $\DR_H$, $\DR_E$, $\DR_O$, and $\DR_\lambda$.
\end{definition}

Every delay-record source is a class record for the value it attains. Indeed, if a smaller terminating source attained the same value, then the required strict inequality would fail. The converse need not hold: a source may be the least source in its own class without setting a new running extremum.

The residue and operation-count theory developed in
\cite{NikzadFrinkleBagherzadeh2026} gives the relationships among these record families. We recall only the consequences needed here. These relationships separate naturally into horizontal inclusions among record types and vertical inclusions from delay records into the corresponding class-record families.

Denote $\CR_\lambda^{\le0}$ by
\[
 \CR_\lambda^{\le0} = \{\clambda(q):q\le0\text{ and the charge class }q\text{ is attained}\},
\]
for the class-record sources belonging to nonpositive charge classes.

\begin{theorem}[Class- and Delay-Record Hierarchies]\label{thm:record-hierarchy}
The class- and delay-record sets satisfy
\begin{equation}\label{eq:record-hierarchy-diagram}
\begin{array}{ccccccc}
\DR_\lambda        &\subsetneq &\DR_O      &\subsetneq &\DR_E      &=          &\DR_H\\[2pt]
\downarrow         &           &\downarrow &           &\downarrow &           &\downarrow\\[2pt]
\CR_\lambda^{\le0 }&\subsetneq &\CR_O      &\subsetneq &\CR_E      &\subsetneq &\CR_H.
\end{array}
\end{equation}
The vertical inclusions express the fact that every delay-record source is a class record at the value it attains.
\end{theorem}

\begin{proof}
This is the global class- and delay-record hierarchy proved in
\cite{NikzadFrinkleBagherzadeh2026}.
\end{proof}

The same theory gives a more specific relation among the odd-count, division-count, and height class records. Let $ b_o=\cO(o)$ be the least source having $o$ odd operations, and put $e_o=E(b_o)$. Then
\begin{equation}\label{eq:shared-class-record}
 \cO(o)=\cE(e_o)=\cH(e_o+o).
\end{equation}
Thus the odd-count class records occur among the division-count class records, and the division-count class records occur among the height-class records.

For charge, the nonnegative classes also have a simple form.

\begin{proposition}[Nonnegative Charge Classes]\label{prop:positive-lambda-records}
For every integer $q\ge0$,
\begin{equation}\label{eq:positive-lambda-records}
 \clambda(q)=2^q.
\end{equation}
\end{proposition}

\begin{proof}
This is the nonnegative-charge part of the class-record hierarchy proved in
\cite{NikzadFrinkleBagherzadeh2026}.
\end{proof}

The negative charge classes have a richer structure and will be studied individually in Section~\ref{sec:individual-records}. For the dyadic anchor problem, however, we first need a different consequence of the delay-record hierarchy. We need to determine whether every offset in a finite range has division count below a prescribed threshold.

\subsection{The Division-Count Envelope}

Let $B\ge1$. To apply the dyadic transport formulas later in the paper, we will need conditions of the form
\[
 E(m)\le N+1
 \qquad\text{for every }1\le m\le B.
\]
Checking the offsets individually is unnecessary. The delay records of $E$ determine the running maximum of the division count and therefore reduce this condition across the range to a single record value.

\begin{definition}[Division-Count Envelope]\label{def:E-envelope}
For $B\ge1$, define the \emph{division-count envelope}
\begin{equation}\label{eq:E-envelope}
 \ME(B)=\max_{1\le m\le B}E(m),
\end{equation}
whenever all complete division counts in the stated range are defined.

Let $d_0<d_1<\cdots<d_J$ be a delay-record list from the common set $\DR_E=\DR_H$, and suppose that the list is complete through its largest source $d_J=d_{\max}$. For $B\le d_{\max}$, define
\begin{equation}\label{eq:dB}
 d(B)=\max\{d_j:d_j\le B\}.
\end{equation}
\end{definition}

So $\ME(B)$ is the largest division count attained by a source not exceeding $B$, while $d(B)$ is the most recent division-count delay record at or before $B$. Because the running maximum of $E$ changes only at an $E$-delay record, this final record determines the envelope.

\begin{lemma}[Delay Envelope]\label{lem:delay-envelope}
If the delay-record list is complete through $B$, then
\begin{equation}\label{eq:delay-envelope}
 \ME(B)=E(d(B)).
\end{equation}
\end{lemma}

\begin{proof}
The running maximum of $E$ increases only at an $E$-delay-record source. By definition, $d(B)$ is the last such source not exceeding $B$. No later source through $B$ has a larger division count, so $\ME(B)=E(d(B))$.
\end{proof}

There is an equivalent threshold formulation that will sometimes be more convenient.

\begin{definition}[Division-Count Threshold]\label{def:DE}
For an integer $t\ge0$, define
\begin{equation}\label{eq:DE}
 \DE(t)=\min\{m\in\Tset:E(m)\ge t\}.
\end{equation}
\end{definition}

This minimum always exists because $2^t\in\Tset$ and $E(2^t)=t$. The source $\DE(t)$ is an $E$-delay record, although its division count need not equal $t$; the running maximum may jump across one or more intermediate values. Thus $\DE(t)$ is a threshold notation rather than an indexing of the delay-record list.

The envelope and threshold formulations are equivalent:
\begin{equation}\label{eq:threshold-envelope}
 \ME(B)\le N+1 \quad\Longleftrightarrow\quad B<\DE(N+2),
\end{equation}
provided the complete division counts through $B$ are defined.

Indeed, the left-hand condition says that no source at or before $B$ has division count at least $N+2$, while the right-hand condition says that the first terminating source attaining such a division count occurs after $B$.

We can conclude that the condition $E(m)\le N+1$ for every $1\le m\le B$ can be verified in either of two equivalent ways: by evaluating the envelope $\ME(B)$ or by comparing $B$ with the threshold $\DE(N+2)$. Since $\DR_E=\DR_H$ by \Cref{thm:record-hierarchy}, the same delay-record sources that govern new height maxima also determine these division-count thresholds.

The record hierarchy and the division-count envelope provide two ingredients for the dyadic anchor problem. The class-record hierarchy identifies least sources attaining specified charge values, while the envelope provides a uniform way to verify $E(m)\le N+1$ across a prescribed range of offsets. In the next section, we develop the dyadic-shell interpretation of the charge and the transport formulas connecting an offset $m$ with the translated source $2^N+m$.

%% file: 04DyadicTransportAndLambdaBreaks.tex
\section{Dyadic Transport and \texorpdfstring{$\lambda$}{lambda}-Class Breaks}
\label{sec:dyadic-transport}

We now return to the anchored integers $2^N+m$. The central question is whether the height of such an integer can be related to a simpler statistic of the offset $m$. The charge $\lambda(m)$ provides such a statistic once the offset trajectory has progressed sufficiently far.

We begin by interpreting $\lambda$ geometrically through movement among dyadic shells. This interpretation records the balance between downward shell crossings and odd shortcut steps that remain within a shell. We then use the finite transport theory of
\cite{NikzadFrinkleBagherzadeh2026}
to compare the shortcut trajectories of $m$ and $2^N+m$ during their first $N$ steps. Once the offset trajectory has entered the terminal cycle, the resulting height formula depends on the offset through $N-\lambda(m)$.

This has an immediate consequence for streak breaks. When an offset satisfies $E(m)\le N+1$, its anchored height can be compared with that of the least source in its $\lambda$-class. In particular, if the first breaking offset satisfies this bound, then it must itself be a $\lambda$-class record. The division-count envelope from \Cref{sec:record-hierarchies} provides a uniform way to verify $E(m)\le N+1$ across a prescribed range of offsets.

\subsection{Geometric Interpretation of the Charge}
\label{subsec:shell-charge}

\begin{definition}[Dyadic Shell and Shell Index]
\label{def:dyadic-shell}
For each integer $j\ge0$, define the \emph{$j$th dyadic shell} by
\[
 D_j=[2^j,2^{j+1})\cap\N.
\]
For a positive integer $x$, define its \emph{shell index} by $j(x)=\floor{\log_2 x}$, so $x\in D_{j(x)}$. In particular, a power of two belongs to the shell beginning at that power.
\end{definition}

\begin{definition}[Finite Shortcut Path]
\label{def:finite-shortcut-path}
A \emph{finite shortcut path} is a finite sequence
\[
 \mathcal F=(a=x_0,x_1,\ldots,x_t=z)
\]
such that $x_{i+1}=T(x_i)$ for $0\le i<t$. We call $a$ the \emph{source} or \emph{initial state}, and $z$ the \emph{endpoint}.

For such a path, let $E_{\mathcal F}=t$ be the number of shortcut steps, and let $O_{\mathcal F}$ be the number of odd inputs among $x_0,x_1,\ldots,x_{t-1}$. Define the finite-path height and charge by
\[
 H_{\mathcal F}=E_{\mathcal F}+O_{\mathcal F}, \qquad \lambda_{\mathcal F}=E_{\mathcal F}-2O_{\mathcal F}.
\]
\end{definition}

\begin{definition}[Shell-Preserving Odd Operation]
\label{def:shell-preserving}
An odd shortcut step $x_i\mapsto T(x_i)$ is \emph{shell-preserving} if $j(T(x_i))=j(x_i)$. The \emph{shell-preserving count} of a finite shortcut path $\mathcal F$ is the number of shell-preserving odd operations along the path and is denoted by $\sigma_{\mathcal F}$.

For a terminating integer $n$, let $\sigma(n)$ be the \emph{shell-preserving count} of its first-arrival shortcut path to $1$.
\end{definition}

These definitions give a geometric way to account for the operations along a finite shortcut path. Every even shortcut step moves down one dyadic shell. An odd shortcut step either moves up one shell or remains in the same shell. The count $\sigma_{\mathcal F}$ records the odd steps of the latter type. Comparing the upward and downward crossings gives a relation among the endpoints, the charge, and the shell-preserving count.

\begin{lemma}[Finite-Path Shell-Counting Identity]
\label{lem:shell-charge}
For every finite shortcut path $\mathcal F$ from $a$ to $z$,
\begin{equation}\label{eq:finite-shell-charge}
 \sigma_{\mathcal F} = j(a)-j(z)-\lambda_{\mathcal F}.
\end{equation}
If $a$ and $z$ belong to the same dyadic shell, then $\sigma_{\mathcal F}=-\lambda_{\mathcal F}$.
\end{lemma}

\begin{proof}
Each even shortcut step decreases the shell index by one. An odd shortcut step satisfies $x<T(x)\le2x$, so it either preserves the shell index or increases it by one.

There are $E_{\mathcal F}-O_{\mathcal F}$ even shortcut steps, yielding that many downward crossings. Of the $O_{\mathcal F}$ odd shortcut steps, $\sigma_{\mathcal F}$ preserve the shell and the remaining $O_{\mathcal F}-\sigma_{\mathcal F}$ move up one shell. Therefore
\begin{align*}
 j(z)-j(a) & = (O_{\mathcal F}-\sigma_{\mathcal F}) -(E_{\mathcal F}-O_{\mathcal F})\\
           & = -\lambda_{\mathcal F}-\sigma_{\mathcal F}.
\end{align*}
Rearranging gives \eqref{eq:finite-shell-charge}. If $j(a)=j(z)$, the second statement follows.
\end{proof}

The identity is finite and does not require eventual arrival at $1$. Moreover, the shell-preserving odd steps need not occur in the shell containing either endpoint. Whether an individual odd step preserves its shell can be decided from the current state. For odd $x\in D_j$,
\begin{equation}\label{eq:shell-preserving-test}
 j(T(x))=j(x)
 \quad\Longleftrightarrow\quad
 3x+1<2^{j+2}.
\end{equation}
The inequality is strict because an output equal to $2^{j+1}$ lies in $D_{j+1}$.

\begin{example}[A Return to the Starting Shell]
\label{ex:shell-return}
Consider the finite shortcut path
\[
 27\to41\to62\to31.
\]
Both endpoints lie in $D_4=[16,32)\cap\N$, but the shell-preserving odd step is $41\to62$, which occurs in $D_5$. Here
\[
 E_{\mathcal F}=3,\qquad O_{\mathcal F}=2,\qquad \lambda_{\mathcal F}=-1,
\]
yielding $\sigma_{\mathcal F}=1=-\lambda_{\mathcal F}$, as predicted by \Cref{lem:shell-charge}.
\end{example}

Applying the finite identity to a complete first-arrival path gives a geometric interpretation of the complete charge.

\begin{corollary}[First-Arrival Shell-Counting Identity]
\label{cor:first-arrival-shell-charge}
For every $n\in\Tset$,
\begin{equation}\label{eq:first-arrival-shell-charge}
 \lambda(n) = j(n)-\sigma(n) = \floor{\log_2 n}-\sigma(n).
\end{equation}
\end{corollary}

\begin{proof}
Apply \Cref{lem:shell-charge} to the complete first-arrival shortcut path from $n$ to $1$. Since $j(1)=0$, the result follows immediately.
\end{proof}

\begin{example}[Shell Counting for $993$]
\label{ex:shell-count-993}
The integer $993$ lies in $D_9=[512,1024)$, so $j(993)=9$. Its complete first-arrival trajectory has $E(993)=61$ and $O(993)=32$, and it follows that
\[
 \lambda(993)=61-2(32)=-3.
\]

The same charge can be recovered from the shell-preserving odd operations. Let $S_j(993)$ denote the number of shell-preserving odd operations occurring in $D_j$ along the first-arrival trajectory of $993$. The nonzero values are
\[
\begin{array}{c|ccccccc}
D_j      & D_4 & D_5 & D_6 & D_8 & D_9 & D_{10} & D_{11}\\[1px] \hhline{========}
         &     &     &     &     &     &        & \\[-10px]
S_j(993) &1    &1    &1    &1    &4    &2       &2
\end{array}
\]
and all other shell counts vanish. Therefore $\sigma(993) = \sum_jS_j(993) = 12$. By \Cref{cor:first-arrival-shell-charge},
\[
 \lambda(993) = j(993)-\sigma(993) = 9-12 = -3.
\]

The shell-preserving odd operations need not occur only in the starting shell. Although $993$ begins in $D_9$, such operations occur both below and above $D_9$, including two each in $D_{10}$ and $D_{11}$. The charge records the difference between the starting shell index and the total number of shell-preserving odd operations; it does not record how those operations are distributed among the shells.
\end{example}

The shell-counting identity also gives a geometric description of the complete charge classes.

\begin{proposition}[Geometric Characterization of Charge Classes]
\label{prop:shell-charge-classes}
For $a,b\in\Tset$,
\begin{equation}\label{eq:shell-class-equality}
 \lambda(a)=\lambda(b) \quad\Longleftrightarrow\quad \sigma(b)-\sigma(a)=j(b)-j(a).
\end{equation}
For every attained charge $q$,
\begin{equation}\label{eq:shell-class-record}
 \clambda(q) = \min\{n\in\Tset:\sigma(n)=j(n)-q\}.
\end{equation}
In particular, for $k>0$ with attained charge $-k$,
\[
 \clambda(-k) = \min\{n\in\Tset:\sigma(n)=j(n)+k\}.
\]
\end{proposition}

\begin{proof}
These statements follow directly from $ \lambda(n)=j(n)-\sigma(n)$ and the definition of a class record.
\end{proof}

Within a fixed dyadic shell, two terminating sources have the same charge if and only if they have the same shell-preserving count. If their starting shells differ, equality of charge requires the shell-preserving counts to change by the same amount.

\begin{example}[One Charge Class Across Several Dyadic Shells]
\label{ex:shell-class}
The following first-arrival data illustrate one charge class appearing in several dyadic shells.
\begin{center}
\begin{tabular}{rrrrrrrr}
\toprule
$n$ & $j(n)$ & $E(n)$ & $O(n)$ & $H(n)$ & $\sigma(n)$ & $j(n)-\sigma(n)$ & $\lambda(n)$\\[1px] \hhline{========}
    &        &        &        &        &             &                  &  \\[-10px]
2   & 1      & 1      & 0      & 1      & 0           & 1                & 1\\
3   & 1      & 5      & 2      & 7      & 0           & 1                & 1\\
7   & 2      & 11     & 5      & 16     & 1           & 1                & 1\\
9   & 3      & 13     & 6      & 19     & 2           & 1                & 1\\
\bottomrule
\end{tabular}
\end{center}

All four integers have charge $1$, although their heights are $1$, $7$, $16$, and $19$. we may conclude that membership in one charge class does not imply equal height. For $2$ and $3$, the source lies in $D_1$ and there are no shell-preserving odd steps, so $ j(n)-\sigma(n)=1$. For $7$,
\[
 j(7)-\sigma(7)=2-1=1,
\]
while for $9$,
\[
 j(9)-\sigma(9)=3-2=1.
\]
In each case, $\lambda(n)=j(n)-\sigma(n)=1$.

Moving to a higher starting shell is compensated by additional shell-preserving odd steps. The common charge class has class record $\clambda(1)=2$.
\end{example}

\subsection{Finite Transport and Dyadic Height Slices}

The shell-counting identity explains what the charge measures along an offset trajectory. We now connect that information to the anchored integer $2^N+m$ by comparing the two shortcut trajectories during their first $N$ steps. 

For finite residue calculations, extend the shortcut map formally by $T(0)=0$. For $t\ge0$ and $m\ge0$, let $o_t(m)$ denote the number of odd inputs among $m,T(m),\ldots,T^{t-1}(m)$, and set $u_t(m)=T^t(m)$. Thus $o_t(0)=u_t(0)=0$. This convention is used only for finite residue calculations and makes no statement about a positive Collatz trajectory. The finite transport theorem of \cite{NikzadFrinkleBagherzadeh2026} specializes to the dyadic anchor as follows.

\begin{lemma}[Finite Dyadic Transport]
\label{lem:finite-transport}
For every nonnegative integer offset $m$ and $0\le t\le N$,
\begin{equation}\label{eq:finite-transport}
 T^t(2^N+m) = 2^{N-t}3^{o_t(m)}+T^t(m).
\end{equation}
In particular,
\begin{equation}\label{eq:finite-transport-boundary}
 T^N(2^N+m) = 3^{o_N(m)}+T^N(m).
\end{equation}
\end{lemma}

\begin{proof}
For $m>0$, this is the specialization of the finite transport theorem in \cite{NikzadFrinkleBagherzadeh2026} to $A=2^N$. For $m=0$, the formula reduces to $T^t(2^N)=2^{N-t}$ for $0\le t\le N$.
\end{proof}

We will also need a bound on the possible offset endpoint.

\begin{lemma}[Endpoint Band]
\label{lem:endpoint-band}
For $0\le m<2^t$, with $o=o_t(m)$, one has
\begin{equation}\label{eq:endpoint-band}
 0\le T^t(m)<3^o.
\end{equation}
Moreover, $\displaystyle \binom{t}{o}$ residues in $[0,2^t)$ have prefix odd count $o$.
\end{lemma}

\begin{proof}
The endpoint estimate follows by the same finite-transport induction underlying the canonical endpoint bound in
\cite{NikzadFrinkleBagherzadeh2026}. The parity sequence of the first $t$ shortcut inputs determines one residue modulo $2^t$. It follows that choosing the $o$ odd positions among the $t$ input positions gives $\displaystyle \binom{t}{o}$ residues with prefix odd count $o$.
\end{proof}

For $t<N$, the first term on the right side of \eqref{eq:finite-transport} is at least $2$, so the anchored trajectory cannot yet have reached $1$. Its first $N$ shortcut steps contribute $N$ divisions and $o_N(m)$ odd operations. From \eqref{eq:finite-transport-boundary},
\begin{equation}\label{eq:anchored-height-boundary}
 H(2^N+m) = N+o_N(m) +H\!\left(3^{o_N(m)}+T^N(m)\right),
\end{equation}
whenever the anchored source terminates. The remaining term is a boundary height. For completed offsets, it reduces to a one-variable dyadic height slice.

\begin{definition}[Dyadic Height and Charge Slices]
\label{def:dyadic-height-slice}
For every $K\ge0$ such that $2^K+1$ terminates, define
\begin{align}
 G_1(K) &=H(2^K+1)-K,\label{eq:G-slice}\\
 Q_1(K) &=\lambda(2^K+1)-K.\label{eq:Q-slice}
\end{align}
Thus $G_1$ and $Q_1$ are defined only for those $K\ge0$ for which $2^K+1$ terminates.
\end{definition}

These are the $b=1$ specializations of the slice functions $G(b,K)$ and $Q(b,K)$ introduced in
\cite{NikzadFrinkleBagherzadeh2026}. $G_1(K)$ and $Q_1(K)$ record the height and charge responses of the dyadic anchor $2^K+1$ after the common dyadic contribution $K$ is removed. We use only these one-variable specializations here; the general two-variable slice machinery remains in the cited paper.

To reduce the boundary expression to these one-variable slices, we need to know when the offset trajectory has already entered the extended terminal cycle by shortcut step $N$. The following definition isolates that condition.

\begin{definition}[$N$-Complete Offset and Window]
\label{def:N-complete}
A terminating offset $m$ is \emph{$N$-complete} if $E(m)\le N+1$. Equivalently, under the extended terminal-cycle convention, $T^N(m)\in\{1,2\}$. A window $1\le m\le B$ is \emph{$N$-complete} if every offset in the window is $N$-complete.
\end{definition}

Completion refers to the offset trajectory, not to the lifted source $2^N+m$. The anchored source need not have reached $1$ by shortcut step $N$.

The completed-offset reduction is the dyadic specialization of the two-variable slice reduction in \cite{NikzadFrinkleBagherzadeh2026}.

\begin{lemma}[Dyadic Transport After Offset Completion]
\label{lem:exact-dyadic-transport}
Let $1\le m\le2^N$, and assume that $m$ and $2^N+m$ terminate. If
\begin{equation}\label{eq:exact-transport-condition}
 E(m)\le N+1,
\end{equation}
then
\begin{equation}\label{eq:exact-dyadic-transport}
 H(2^N+m) = N+G_1\!\left(N-\lambda(m)\right).
\end{equation}
\end{lemma}

\begin{proof}
This is the specialization of the two-variable height-slice formula in
\cite{NikzadFrinkleBagherzadeh2026}
to
\[
 A=2^N, \qquad \alpha=N,\qquad \beta=0,\qquad b=1,\qquad r=m.
\]
Its sufficient condition $\alpha\ge E(r)-1$ becomes $E(m)\le N+1$, and the slice coordinate becomes $N-\lambda(m)$.
\end{proof}

The corresponding charge formula is obtained from the same completed slice reduction.

\begin{corollary}[Completed Dyadic Charge Transport]
\label{cor:completed-dyadic-charge}
Let $1\le m\le2^N$, and assume that $m$ and $2^N+m$ terminate. If $E(m)\le N+1$ and $N\ge\lambda(m)$, then
\begin{align}
 \lambda(2^N+m)  &=N+Q_1\!\left(N-\lambda(m)\right)\label{eq:completed-dyadic-Q}\\
                 &=\lambda(m)+\lambda\!\left(2^{N-\lambda(m)}+1\right).\label{eq:completed-dyadic-charge}
\end{align}
\end{corollary}

\begin{proof}
This is the $b=1$ dyadic specialization of the completed charge-slice formula in
\cite{NikzadFrinkleBagherzadeh2026}. Using \eqref{eq:Q-slice},
\[
N+Q_1(N-\lambda(m)) =N+\lambda\!\left(2^{N-\lambda(m)}+1\right) -(N-\lambda(m)),
\]
which gives \eqref{eq:completed-dyadic-charge}.
\end{proof}

This identifies the actual charge class of a completed lifted source. In particular, two completed offsets can lie in different offset charge classes and nevertheless enter the same actual charge class inside the dyadic shell.

\begin{proposition}[Actual Charge Classes in a Completed Dyadic Shell]
\label{prop:actual-shell-charge-classes}
Let $N\ge1$ and $1\le a,b\le2^N$. Assume that $a$ and $b$ terminate and are $N$-complete, that $N\ge\max\{\lambda(a),\lambda(b)\}$, and that the lifted sources $2^N+a$ and $2^N+b$ terminate. Then
\begin{equation}\label{eq:actual-shell-charge-equivalence}
 \lambda(2^N+a)=\lambda(2^N+b)
\end{equation}
if and only if
\begin{equation}\label{eq:offset-anchor-charge-equivalence}
 \lambda(a)+\lambda\!\left(2^{N-\lambda(a)}+1\right) = \lambda(b)+\lambda\!\left(2^{N-\lambda(b)}+1\right).
\end{equation}
Consequently, equal offset charges are sufficient for equality of the actual lifted charges, but they are not required: distinct offset charges may merge when the two anchor-response expressions in \eqref{eq:offset-anchor-charge-equivalence} agree.
\end{proposition}

\begin{proof}
Apply \Cref{cor:completed-dyadic-charge} to $a$ and $b$.
\end{proof}

Completed dyadic transport has two related consequences. The height formula depends on the offset only through the coordinate $N-\lambda(m)$, while the charge formula identifies which actual $\lambda$-class inside the shell contains the lifted source. The latter distinction will reappear in Section~\ref{sec:signatures}, where eventual finite-signature equality is identified with equality of complete charge.

The hypothesis $E(m)\le N+1$ has a direct dynamical meaning:
\begin{equation}\label{eq:terminal-cycle-equivalence}
 E(m)\le N+1 \quad\Longleftrightarrow\quad T^N(m)\in\{1,2\}.
\end{equation}
Indeed, immediately before the final division in the first-arrival trajectory, the shortcut trajectory is at $2$, so it enters the extended terminal cycle at shortcut step $E(m)-1$.

Combining the completed transport formula with the shell-counting identity gives a geometric form of the same result.

\begin{corollary}[Shell-Count Formulation of Dyadic Transport]
\label{cor:shell-dyadic-transport}
Under the hypotheses of \Cref{lem:exact-dyadic-transport},
\begin{equation}\label{eq:shell-dyadic-transport}
 H(2^N+m) = N+G_1\!\left(N-j(m)+\sigma(m)\right).
\end{equation}
In particular, if $m\in D_j$, the anchored height depends only on $N$, $j$, and $\sigma(m)$.
\end{corollary}

\begin{proof}
Substitute $\lambda(m)=j(m)-\sigma(m)$ from \eqref{eq:first-arrival-shell-charge} into
\eqref{eq:exact-dyadic-transport}.
\end{proof}

For example, the offsets $2$, $3$, $7$, and $9$ from \Cref{ex:shell-class} all satisfy $E(m)\le N+1$ whenever $N\ge12$. For such $N$, assuming the corresponding anchored trajectories terminate,
\[
 H(2^N+2) = H(2^N+3) = H(2^N+7) = H(2^N+9) = N+G_1(N-1).
\]
The offsets themselves have different heights, but their common charge gives them the same anchored height once the completion condition holds.

\subsection{Replacement by \texorpdfstring{$\lambda$}{lambda}-Class Representatives}

The completed transport formula depends on an offset through its charge. More strongly, if an offset satisfies $E(a)\le N+1$, then the least source in its $\lambda$-class also satisfies this bound, and the two corresponding anchored sources have the same height whenever they terminate. So a prescribed range of offsets can be reduced to the least source in each represented charge class. The division-count envelope provides a convenient uniform way to verify the required bound across the range.

\begin{theorem}[Pointwise Class-Representative Reduction]
\label{thm:class-representative-reduction}
Fix $N\ge1$, let $1\le a\le2^N$ terminate, and put $c=\clambda(\lambda(a))$. If $E(a)\le N+1$, then $E(c)\le E(a)\le N+1$. 

Moreover, the two anchored trajectories satisfy
$T^N(2^N+a)=T^N(2^N+c)$. Consequently, $2^N+a$
terminates if and only if $2^N+c$ terminates, and whenever
they terminate,
\begin{equation}\label{eq:class-representative-equality}
H(2^N+a)=H(2^N+c).
\end{equation}

As a result, if $1\le B\le2^N$, every offset $1\le a\le B$ terminates, every anchored source $2^N+a$ with $1\le a\le B$ terminates, and $\ME(B)\le N+1$, then \eqref{eq:class-representative-equality} holds for every $1\le a\le B$. So $\ME(B)\le N+1$ is a uniform certificate across the range; it is not needed for the pointwise replacement of a single offset.
\end{theorem}

\begin{proof}
Put $q=\lambda(a)=\lambda(c)$. We first show that $O(c)\le O(a)$. Suppose instead that $d=O(c)-O(a)\ge1$. Since the two sources have equal charge, $E(c)-E(a)=2d$. Using the residue identity,
\[
\frac{c}{a} = \frac{2^{E(c)-E(a)}}{3^{O(c)-O(a)}} \frac{\rho(a)}{\rho(c)} = \left(\frac43\right)^d\frac{\rho(a)}{\rho(c)}.
\]
Since $1\le\rho(a)$ and $\rho(c)<4/3$,
\[
\frac{c}{a} > \left(\frac43\right)^d\frac34 = \left(\frac43\right)^{d-1} \ge1,
\]
contradicting $c\le a$. Therefore $O(c)\le O(a)$, giving
\[
E(c) = q+2O(c) \le q+2O(a) = E(a).
\]
Hence $E(c)\le E(a)\le N+1$.

Set $K=N-q$. We have $K\ge0$. Indeed, if $O(a)=0$, then $a=2^{E(a)}\le2^N$, so $q=E(a)\le N$. If $O(a)\ge1$, then $q=E(a)-2O(a)\le N-1$.

For any terminating offset $m$ satisfying $E(m)\le N+1$ and $\lambda(m)=q$, the extended terminal cycle gives
\[
\bigl(o_N(m),T^N(m)\bigr) =
\begin{cases}
(K/2,1),    &K\text{ even},\\
((K+1)/2,2),&K\text{ odd}.
\end{cases}
\]
Both $a$ and $c$ satisfy these hypotheses, so they have the same odd count and the same endpoint at cut $N$.

For $0\le t<N$, the finite transport identity gives
\[
T^t(2^N+m) = 2^{N-t}3^{o_t(m)}+T^t(m).
\]
The first term on the right is even, so during the first $N$ shortcut steps the lifted source $2^N+m$ has the same parity as its offset trajectory. Consequently, at cut $N$,
\[
T^N(2^N+m)=3^{o_N(m)}+T^N(m).
\]
Since $a$ and $c$ have the same values of $o_N$ and $T^N$, we obtain
\[
T^N(2^N+a) = 3^{o_N(a)}+T^N(a) = 3^{o_N(c)}+T^N(c) = T^N(2^N+c).
\]
The two lifted sources meet after $N$ shortcut steps and share the entire tail from that point onward. As a result, $2^N+a$ terminates if and only if $2^N+c$ terminates.

When they terminate, their first $N$ shortcut steps have the same number of odd inputs and their remaining tails are identical. Their ordinary Collatz heights are  equal, giving $H(2^N+a)=H(2^N+c)$.

Finally, suppose the stated hypotheses hold through $B$. Since $\ME(B)\le N+1$, every $1\le a\le B$ satisfies $E(a)\le N+1$. Applying the pointwise result to each such $a$ proves \eqref{eq:class-representative-equality} throughout the range.
\end{proof}

We can now apply this reduction to the first streak break.

\begin{corollary}[The First Break Is a $\lambda$-Class Record]
\label{cor:first-break-class-record}
Let $N\ge1$, and suppose that $r_N$ is defined with $r_N\le2^N$. If $E(r_N)\le N+1$, then
\begin{equation}\label{eq:first-break-is-class-record}
 r_N=\clambda(\lambda(r_N)).
\end{equation}
\end{corollary}

\begin{proof}
Put $c=\clambda(\lambda(r_N))$. By definition, $c\le r_N$. If $c<r_N$, then the definition of the first break gives $H(2^N+c)=h_N$. Since $E(r_N)\le N+1$, \Cref{thm:class-representative-reduction} applies to $r_N$ and gives $H(2^N+r_N)=H(2^N+c)=h_N$, contradicting \eqref{eq:first-break-characterization}. This shows that $c=r_N$.
\end{proof}

Using \eqref{eq:shell-class-record}, the above conclusion may also be written as
\begin{equation}\label{eq:shell-first-break}
 r_N = \min\{m\in\Tset: \sigma(m)-j(m) = \sigma(r_N)-j(r_N)\}.
\end{equation}
This tells us that the first breaking offset is the least source attaining its value of $\sigma(m)-j(m)$.

The preceding corollary identifies the breaking offset once its pointwise completion condition is known. For a prescribed search range, the same result gives a practical reduction: under a uniform completion certificate, only the $\lambda$-class records need to be tested.

\begin{corollary}[Reduction to Class Records]\label{cor:reduction-class-records}
Fix $N\ge1$, and let $B\le2^N$ be a verified breaking bound. Suppose that every offset $1\le m\le B$ and every anchored source $2^N+m$ with $1\le m\le B$ terminates, and that $\ME(B)\le N+1$. Then the first breaking offset $r_N$ is the least $\lambda$-class record $c\le B$ for which $H(2^N+c)\ne H(2^N+1)$.
\end{corollary}

\begin{proof}
Since $B$ is a verified breaking bound, $r_N$ is defined and $r_N\le B$. The envelope hypothesis gives $E(r_N)\le N+1$, so \Cref{cor:first-break-class-record} shows that $r_N$ is a $\lambda$-class record.

Therefore there is a $\lambda$-class record not exceeding $B$ that changes the anchored height. Let $c$ be the least such record. Since $r_N$ is one of them, $c\le r_N$. If $c<r_N$, then
\[
H(2^N+c)\ne H(2^N+1),
\]
contradicting the definition of $r_N$ as the first breaking offset. We conclude that $c=r_N$.
\end{proof}

For an a priori reduction across a prescribed range, it remains useful to verify $\ME(B)\le N+1$. The delay-record hierarchy from \Cref{sec:record-hierarchies} provides such a verification from a finite delay table.

\subsection{Verification by a Delay Table}

The running maximum of $E$ changes only at an $E$-delay record. Since $\DR_E=\DR_H$, a complete height-delay table through $B$ also determines the division-count envelope through $B$.

\begin{theorem}[Delay-Envelope Criterion]
\label{thm:delay-envelope-criterion}
Fix $N\ge1$. Assume:
\begin{enumerate}[label=(\roman*)]
 \item every offset $1\le m\le B$ and every anchored integer $2^N+m$ with $1\le m\le B$ terminates;
 \item a certified table contains every height-delay record through $d_{\max}$;
 \item $B$ is a verified breaking bound with $1\le B\le\min(2^N,d_{\max})$;
 \item the final listed delay-record source $d(B)\le B$ satisfies
 \begin{equation}\label{eq:delay-table-hypothesis}
  E(d(B))\le N+1.
 \end{equation}
\end{enumerate}
Then every offset $m\le B$ satisfies $E(m)\le N+1$. Every such offset has the anchored height of its $\lambda$-class representative, the first breaking offset is a $\lambda$-class record, and the first break can be found by testing the $\lambda$-class records not exceeding $B$.
\end{theorem}

\begin{proof}
Since $\DR_E=\DR_H$, the certified height-delay table is also complete for $E$-delay records through $d_{\max}$. Because $B\le d_{\max}$, \eqref{eq:delay-envelope} and hypothesis~(iv) give $\ME(B)=E(d(B))\le N+1$. Hypothesis~(i), together with $B\le2^N$, supplies the remaining assumptions of \Cref{thm:class-representative-reduction}. The stated conclusions then follow from \Cref{cor:first-break-class-record,cor:reduction-class-records}.
\end{proof}

\begin{remark}[Sufficient, Not Necessary]
\label{rem:sufficient-not-necessary}
The envelope condition is sufficient for a range-wide class-record reduction but is not necessary for the first-break conclusion. Even the sharper pointwise condition $E(r_N)\le N+1$ fails in the examples below. The pairs
\begin{equation}\label{eqn:cntrexamplesN}
 (N,r_N)=(19,31),(25,27),(26,27),(64,27)
\end{equation}
satisfy $E(31)=67$ and $E(27)=70$, so $E(r_N)>N+1$ in each case. Moreover, $\ME(r_N)=70>N+1$, yet
\[
31=\clambda(-11)
\qquad\text{and}\qquad
27=\clambda(-12).
\]
A first break may still be a $\lambda$-class record even when neither the pointwise completion condition nor the range-wide envelope condition holds.
\end{remark}

\begin{example}[The Exponent $N=14499$]
\label{ex:N14499}
A direct anchored computation gives
\begin{align*}
 H(2^{14\a499}+1)        &=103\a272,\\
 H(2^{14\a499}+55\a187\a302) &=103\a272,\\
 H(2^{14\a499}+55\a187\a303) &=105\a195.
\end{align*}
These values verify the endpoint height difference at $B = 55\a187\a303$; termination of all intermediate anchored sources will follow from the class-representative checks below.

The final height-delay source below $B$ is $d(B)=36\a791\a535$, with
\[
 E(d(B))=466,\qquad O(d(B))=278,\qquad H(d(B))=744.
\]
A complete check of the offsets through $B$ gives $\ME(B)=466\le14\a500=N+1$.

The source $55\a187\a303=\clambda(-89)$ has
\[
 E=465,\qquad O=277,\qquad H=742,\qquad \lambda=-89.
\]
All smaller $\lambda$-class representatives $c<B$, including $\clambda(0)=1$, have been checked to satisfy
\[
 H(2^{14\a499}+c)=103\a272.
\]
Every offset $m\le B$ terminates and satisfies $E(m)\le N+1$, and its class representative satisfies $\clambda(\lambda(m))\le m\le B$. By \Cref{thm:class-representative-reduction}, the lifted source $2^N+m$  terminates and has the height of its checked lifted representative. Therefore all anchored heights through $B$ are defined, so $B$ is a verified breaking bound. Since every representative below $B$ preserves the initial anchored height, \Cref{cor:reduction-class-records} gives $r_{14\a499}=55\a187\a303$ and $S_{14\a499}=55\a187\a302$.

Since $2^{25}\le55187303<2^{26}$, the shell-counting identity gives $\sigma(55\a187\a303)=25+89=114$. This breaking offset is the least terminating source whose shell-preserving count exceeds its starting shell index by $89$.

The conclusion uses three pieces of information: a verified endpoint height difference, the known delay envelope through that bound, and the preceding class-representative checks.
\end{example}

The delay-envelope criterion gives a clean reduction when the relevant offset window is $N$-complete. We finish by recording what changes when this condition fails.

\subsection{Boundary of the Transport Theorem}

The preceding delay-envelope verification requires a complete delay table through the selected bound $B$, termination of the stated trajectories, and $\ME(B)\le N+1$. The pointwise class-representative reduction requires only $E(m)\le N+1$ for the offset being replaced. If an offset satisfies $E(m)>N+1$, then $T^N(m)$ has not yet entered the terminal cycle. In that case, the boundary expression
\[
 H(2^N+m) = N+o_N(m) +H\!\left(3^{o_N(m)}+T^N(m)\right)
\]
generally depends on more than the complete charge $\lambda(m)$.

The shell-counting identity remains valid, but by itself it does not supply the missing transport conclusion.

For example, take $N=2$ and the offsets $2$ and $3$. They lie in the same dyadic shell and satisfy
\[
 \sigma(2)=\sigma(3)=0, \qquad \lambda(2)=\lambda(3)=1.
\]
Nevertheless,
\[
 H(2^2+2)=H(6)=8, \qquad H(2^2+3)=H(7)=16.
\]
Here $E(3)=5>N+1=3$, so the completion hypothesis fails.

The finite-path shell identity gives another description of the information present at shortcut step $N$. Let $z=T^N(m)$, and let $\sigma_N(m)$ count the shell-preserving odd steps among the first $N$ shortcut steps of the offset, using the extended terminal-cycle convention when necessary. Since the charge of this prefix is $ N-2o_N(m)$, \eqref{eq:finite-shell-charge} gives
\begin{equation}\label{eq:shell-prefix-odd-count}
 o_N(m) = \frac{N-j(m)+j(z)+\sigma_N(m)}{2}.
\end{equation}

When $z\in\{1,2\}$, the remaining first-arrival steps, together with any additional steps on the terminal cycle, contribute no shell-preserving odd operation. Hence $\sigma_N(m)=\sigma(m)$. Before the trajectory enters the terminal cycle, however, neither the state $z$ nor the prefix shell-preserving count is determined by the total charge alone.

As noted in \Cref{rem:sufficient-not-necessary}, the envelope condition may fail even when the observed first breaking offset is still a $\lambda$-class record. In the listed examples, $\ME(r_N)>N+1$, so at least one offset $m\le r_N$ has not entered the extended terminal cycle by shortcut step $N$. The first break nevertheless remains the least source in its charge class.

So failure of the envelope condition marks a limitation of the present proof, not necessarily a failure of the class-record phenomenon.

One possible extension would be to prove that the first break always occurs before the first source whose division count exceeds $N+1$, namely $r_N<\DE(N+2)$. Such an inequality would preserve the current transport argument through the first break. The verified exceptions above show that this cannot explain every observed case: whenever $\ME(r_N)>N+1$, one necessarily has $\DE(N+2)\le r_N$.

For these cases, an extension would require a stronger result showing that offsets with the same complete charge can still produce the same anchored height even when their states at shortcut step $N$ lie outside the extended terminal cycle. No such result is used here.

The available numerical data suggest that failures of the envelope condition are concentrated at small exponents. As the observed breaking $\lambda$-class records grow, their division-count envelopes appear to increase much more slowly than the corresponding anchor exponents. Beyond the four small verified exceptions given in \eqref{eqn:cntrexamplesN}, the inequality $\ME(B)\le N+1$ appears to hold with a growing margin for the observed breaking offsets. This suggests that the envelope condition may hold for all sufficiently large $\lambda$-class breaks, but the present results do not establish such eventual behavior.

%% file: 05IndividualLambdaClassRecords.tex
\section{Individual \texorpdfstring{$\lambda$}{lambda}-Class Records by Index}
\label{sec:individual-records}

The results in this section concern attained charge classes. The algebraic inverse moves relate neighboring charge levels, but a descent from an attained charge $q$ to $q-1$ requires an odd terminating member of charge $q$ congruent to $2$ modulo $3$. The existence of such a member is not yet known for every attained nonpositive charge class. Equivalently, it is not known that every negative integer occurs as a charge. We  organize the results below according to the number of odd operations allowed.

The main object is the least charge attainable when the odd-operation count is bounded. As that bound increases, the least attainable charge may remain constant or decrease. The resulting staircase records when new negative charge classes first become possible.

\subsection{The Charge Frontier}

For $k\in\Nzero$, define the \emph{charge frontier}
\[
 \ell_k = \min\{\lambda(n):n\in\Tset,\ O(n)\le k\}.
\]
This minimum exists because the defining set is nonempty and $E(n)\ge O(n)$ implies $\lambda(n)=E(n)-2O(n)\ge-k$ whenever $O(n)\le k$.

To determine how the frontier can change as \(k\) increases, it is useful to relate it to the odd-count class records recalled in \Cref{sec:record-hierarchies}. Put
\[
 b_o=\cO(o), \qquad e_o=E(b_o), \qquad q_o=\lambda(b_o)=e_o-2o.
\]
The record theory of \cite{NikzadFrinkleBagherzadeh2026} shows that $e_o$ is the least division count attained at odd count $o$, and that
\begin{equation}\label{eq:q-unit-bound}
 q_{o+1}\ge q_o-1.
\end{equation}
Consequently,
\begin{equation}\label{eq:frontier-q}
 \ell_k=\min_{0\le o\le k}q_o.
\end{equation}

\begin{lemma}[Order Within One Charge Class]\label{lem:fixedcharge}
If $x,y\in\Tset$ satisfy $\lambda(x)=\lambda(y)$ and $O(x)>O(y)$, then $x>y$.
\end{lemma}

\begin{proof}
This is the fixed-charge ordering proved in
\cite{NikzadFrinkleBagherzadeh2026}.
\end{proof}

\begin{lemma}[Unit Drops]\label{lem:drops}
We have $\ell_0=0$ and $\ell_{k-1}-1\le \ell_k\le \ell_{k-1}$  for $k\ge1$. If $\ell_k<\ell_{k-1}$, then the new frontier value is attained at odd count $k$. Every source attaining $\ell_k$ with odd count at most $k$ therefore has odd count $k$. Moreover, the least source of charge $\ell_k$ is odd and has an odd next shortcut state.
\end{lemma}

\begin{proof}
Since the sources with odd count zero are powers of two, $\ell_0=0$. The inequality $\ell_k\le\ell_{k-1}$ follows immediately from the definition.

Suppose now that $\ell_k<\ell_{k-1}$. By \eqref{eq:frontier-q}, the new minimum must occur at $q_k=\ell_k$. Since $q_k\ge q_{k-1}-1$ by \eqref{eq:q-unit-bound}, and $q_{k-1}\ge\ell_{k-1}$, we obtain $\ell_k\ge\ell_{k-1}-1$. So every strict frontier drop is by one.

Let $a=\clambda(\ell_k)$. Since charge $\ell_k$ does not occur at any odd count below $k$, we have $O(a)\ge k$. On the other hand, $q_k=\ell_k$, so the source $b_k=\cO(k)$ has $O(b_k)=k$ and $\lambda(b_k)=\ell_k$. If $O(a)>k$, then \Cref{lem:fixedcharge} gives $a>b_k$, contradicting the definition of $a$ as the least source of charge $\ell_k$, giving $O(a)=k$. The class-record hierarchy of \cite{NikzadFrinkleBagherzadeh2026} shows that $a=\cO(k)$, and in particular $a$ is odd.

Put $u=T(a)$. Then
\[
 O(u)=k-1, \qquad \lambda(u)=\lambda(a)+1=\ell_k+1=\ell_{k-1}.
\]
If $u$ were even, then $u/2$ would have odd count $k-1$ and charge
\[
 \lambda(u/2)=\lambda(u)-1=\ell_k,
\]
contradicting the first occurrence of $\ell_k$ at odd count $k$, proving that $u$ is odd.
\end{proof}

For each attained charge $L\le0$, define its \emph{first-occurrence index} by
\[
 \kappa(L) = \min\{k:\ell_k=L\}.
\]
We set $\kappa(0)=0$.

So $\kappa(L)$ is the least odd-count bound at which charge $L$ becomes attainable. Since the frontier begins at zero and decreases only by unit steps, every attained negative charge has a well-defined first-occurrence index.

The first-occurrence index now identifies the operation counts of the corresponding charge-class record.

\begin{theorem}[First Occurrence of a Negative Charge Class]
\label{thm:first-negative-class}
Let $L<0$ be attained, put $k=\kappa(L)$, and set $a=\clambda(L)$. Then
\[
 O(a)=k, \qquad E(a)=2k+L, \qquad H(a)=3k+L.
\]
Moreover,
\begin{equation}\label{eq:simultaneous}
 a = \cO(k) = \cE(2k+L) = \cH(3k+L).
\end{equation}
The source $a$ is odd, and its first gap after the initial odd operation is $g_1=1$.
\end{theorem}

\begin{proof}
By the definition of $\kappa(L)$ and \Cref{lem:drops}, charge $L$ first occurs at odd count $k$. The class-record hierarchy proved in
\cite{NikzadFrinkleBagherzadeh2026}
then gives $a=\cO(k)$. Since $\lambda(a)=E(a)-2O(a)=L$, we obtain $E(a)=2k+L$, and hence $H(a)=3k+L$. The same class-record hierarchy gives
\[
 \cO(k) = \cE(2k+L) = \cH(3k+L),
\]
which proves \eqref{eq:simultaneous}.

Finally, \Cref{lem:drops} shows that $a$ is odd and that $T(a)$ is odd. Therefore the first odd block contains one division by two, so $g_1=1$.
\end{proof}

So the new information supplied by the frontier is not the class-record hierarchy itself, but the index $k=\kappa(L)$ at which a negative charge class first becomes attainable.

The same frontier also governs a family of canonical finite-cut endpoints.

\subsection{Canonical Endpoints of the Form \texorpdfstring{$3^k+1$}{3\string^k+1}}

For $n\ge1$, define $\eta(n)=T^{j(n)}(n)$, and for a positive integer $z$, define
\[
 c_\eta(z) = \min\{n\ge1:\eta(n)=z\},
\]
with value $+\infty$ if no such source exists.

If $2^N\le n<2^{N+1}$, then $j(n)=N$, so $\eta(n)$ records the endpoint after $N$ shortcut steps. We call this prescribed time the \emph{canonical cut}. The function $\eta$ is defined for every positive integer, regardless of whether its trajectory terminates.

\begin{theorem}[Canonical Endpoint Minimum]\label{thm:canonical}
For every $k\ge1$,
\begin{equation}\label{eq:canonical}
 c_\eta(3^k+1) = 2^{2k+\ell_k}+\clambda(\ell_k).
\end{equation}
If $N_k=2k+\ell_k$, then $N_k$ increases by two when the frontier remains constant and by one when the frontier drops.
\end{theorem}

\begin{proof}
Express a source in its dyadic shell as $n=2^N+m$, with $0\le m<2^N$. By \Cref{lem:finite-transport,lem:endpoint-band}, the canonical endpoint has the form $\eta(n)=3^r+u$, where $r=o_N(m)$, $u=T^N(m)$, and $0\le u<3^r$.

The intervals $[3^r,2\cdot3^r)$ are pairwise disjoint. Since $3^k+1\in[3^k,2\cdot3^k)$, the equality $\eta(n)=3^k+1$ forces $r=k$ and $u=1$.

Thus $m>0$, and its shortcut trajectory has reached $1$ by step $N$. After its first arrival at $1$, it may have completed some number $s\ge0$ of terminal cycles, yielding $N=E(m)+2s$ and $k=O(m)+s$. It follows that $O(m)\le k$ and
\[
 N = E(m)+2(k-O(m)) = 2k+\lambda(m).
\]
Since $\lambda(m)\ge\ell_k$, every source with canonical endpoint $3^k+1$ satisfies $N\ge2k+\ell_k$.

Conversely, let $m\in\Tset$, where $O(m)\le k$, and put
\[
 N = 2k+\lambda(m) = E(m)+2(k-O(m)).
\]
Padding the first-arrival trajectory by terminal cycles gives $o_N(m)=k$ and  $T^N(m)=1$.

Finally, we verify $m<2^N$. If $O(m)>0$, then the residue identity gives $m<2^{E(m)}\le2^N$. If $O(m)=0$, then $m=2^{E(m)}$, while $N=E(m)+2k>E(m)$ because $k\ge1$. The required shell condition holds.

The least possible shell exponent is $N_k=2k+\ell_k$. Within that shell, the least eligible offset having charge $\ell_k$ is $\clambda(\ell_k)$. It follows that
\[
 c_\eta(3^k+1) = 2^{2k+\ell_k}+\clambda(\ell_k).
\]

Finally, \Cref{lem:drops} gives $\ell_k-\ell_{k-1}\in\{0,-1\}$. Therefore
\[
 N_k-N_{k-1} = 2+\ell_k-\ell_{k-1}
\]
is respectively $2$ or $1$.
\end{proof}

The theorem identifies the least source reaching the prescribed endpoint at its canonical cut. It does not assert that this source itself terminates, because the endpoint $3^k+1$ has not been assumed to terminate.

The restriction $k\ge1$ is necessary. The endpoint $2$ does not lie in any of the canonical bands $[3^r,2\cdot3^r)$.

\subsection{Plateaus and Consecutive Frontier Drops}

The canonical endpoint formula records the frontier value at each odd-count bound. We now examine how long a given frontier value can persist and what arithmetic condition forces the next unit drop. A \emph{plateau} of the charge frontier is a maximal consecutive interval of indices on which $\ell_k$ is constant.

Let $L\le0$ be an attained charge. Define
\[
 U_L = \{u\in\Tset: u\text{ odd}, \lambda(u)=L, u\equiv2\pmod3\}.
\]
If $U_L$ is nonempty, let $m_L=\min U_L$.

The congruence condition identifies those sources in charge class $L$ that can occur immediately after an odd source whose charge is $L-1$.

\begin{theorem}[Next Attained Charge Class]\label{thm:nextclass}
The charge class $L-1$ is attained if and only if $U_L$ is nonempty. In that case,
\begin{equation}\label{eq:nextclass}
 \clambda(L-1) = \frac{2m_L-1}{3}, \qquad \kappa(L-1)=O(m_L)+1.
\end{equation}
The plateau $\ell_k=L$ runs from $k=\kappa(L)$ through $k=O(m_L)$, inclusive. If $U_L$ is empty, then the frontier never drops below $L$.
\end{theorem}

\begin{proof}
Let $u\in U_L$. Then $a=(2u-1)/3$ is a positive odd integer. Since $u\equiv2\pmod3$ and $u$ is odd, one has $u\ge5$, so $a>1$. Moreover, $T(a)=u$, giving $\lambda(a)=L-1$ and $O(a)=O(u)+1$ and the charge class $L-1$ is attained.

Conversely, suppose that $L-1$ is attained, and let $a=\clambda(L-1)$. By \Cref{thm:first-negative-class}, $a$ is odd and has $g_1=1$. We may conclude that $u=T(a)=(3a+1)/2$ is odd. Since $3a+1=2u$, we have $u\equiv2\pmod3$. Also, $\lambda(u)=L$. Therefore $u\in U_L$.

The maps $u\longmapsto (2u-1)/3$ and $a\longmapsto(3a+1)/2$ are strictly increasing on the relevant domains. Minimality gives
\[
 \clambda(L-1) = \frac{2m_L-1}{3}.
\]
The first-occurrence theorem then gives $\kappa(L-1)=O(m_L)+1$.

Since the frontier decreases only by unit steps, it is equal to $L$ until charge $L-1$ first becomes attainable. This implies that the plateau begins at $ \kappa(L)$ and ends at $O(m_L)$.

If $U_L$ is empty, then $L-1$ is unattained. No lower charge can be attained either, because the frontier can descend from zero only through successive unit drops. Therefore the frontier remains at $L$.
\end{proof}

The congruence restriction in $U_L$ is essential. The least member of $U_L$ need not be the least source of the entire charge class $L$. In some cases, however, the class record itself lies in $U_L$. Then the next frontier drop is forced, and the same mechanism may repeat.

\begin{corollary}[A Forced Run]\label{cor:forced}
For a prime $p$ and a positive integer $x$, let $\ord_p(x)$ denote the exponent of $p$ dividing $x$.

Let $L<0$ be attained, put $c=\clambda(L)$, and let $r=\ord_3(c+1)$. Then, for $0\le j\le r$, one has
\begin{equation}\label{eq:forced}
 \clambda(L-j) = \frac{2^j(c+1)}{3^j}-1, \qquad \kappa(L-j)=\kappa(L)+j.
\end{equation}
\end{corollary}

\begin{proof}
If $r=0$, there is nothing to prove. If $r>0$, then $c\equiv2\pmod3$. Since $c$ is the least source in its entire charge class, it is also the least member of $U_L$. By
\Cref{thm:nextclass},
\[
 \clambda(L-1) = \frac{2c-1}{3} = \frac{2(c+1)}{3}-1,
\]
and $\kappa(L-1)=\kappa(L)+1$.

For the new class record,
\[
 \clambda(L-1)+1 = \frac{2(c+1)}{3}.
\]
Multiplication by $2$ does not change the $3$-adic valuation, while division by $3$ lowers it by one. Hence
\[
 \ord_3\!\left(\clambda(L-1)+1\right) = r-1.
\]
The same argument may be repeated until the valuation reaches zero. Iteration gives
\[
 \clambda(L-j) = \frac{2^j(c+1)}{3^j}-1
\]
and $\kappa(L-j)=\kappa(L)+j$ for $0\le j\le r$.
\end{proof}

The end of a forced run does not imply that the frontier must remain constant at the next index. Another eligible source may cause another immediate unit drop. Thus the forced-run formula determines only part of the full frontier schedule.

In particular, the following three statements are equivalent, but none is established here:
\[
\begin{gathered}
\text{every negative charge is attained},\\
\ell_k\longrightarrow-\infty,\\
\text{every attained nonpositive frontier plateau eventually ends}.
\end{gathered}
\]
Because the frontier begins at zero and decreases only by unit steps, it tends to $-\infty$ if and only if every negative charge is eventually attained. The same unit-step property shows that this occurs if and only if every attained nonpositive plateau eventually ends.

The results of this section describe the charge classes through the odd counts at which new negative charges first become attainable and through several consequences of those first occurrences. We now turn to a complementary finite-depth description. Instead of following complete trajectories to $1$, we stop every source after the same number of shortcut steps and record the information visible at that cut. These finite signatures will produce a sequence of finite coalescence partitions whose limiting classes, for terminating sources, are the complete $\lambda$-classes studied above.

%% file: 06SignaturesAndLambdaClassRecords.tex
\section{Finite Signatures and \texorpdfstring{$\lambda$}{lambda}-Class Records}
\label{sec:signatures}

The preceding sections describe complete charge classes through terminating trajectories and their least representatives. We now approach the same classes from finite trajectory data.

Fix a shortcut depth $t$. Rather than following a source to $1$, we record only its endpoint after $t$ shortcut steps together with the number of odd inputs encountered along those steps. This information partitions the positive integers into finite coalescence classes. As the cut moves farther along the trajectories, classes may merge but cannot split. On terminating sources, the limiting classes will be the complete $\lambda$-classes.

The construction is closely related to Karl Frinkle's dyadic sieve and ticker-tape representation~\cite{Ticker2026}. Here we formulate it in terms of the prefix odd count and shortcut endpoint introduced in \Cref{sec:dyadic-transport}. This formulation makes the connection with complete charge explicit.

\subsection{Finite Signatures at a Fixed Cut}

Recall that $o_t(n)$ is the number of odd inputs among the first $t$ shortcut steps of $n$, and $u_t(n)=T^t(n)$ is the endpoint after those steps. We retain the formal zero-residue convention from Section~\ref{sec:dyadic-transport}: $T(0)=0$ and $o_t(0)=u_t(0)=0$, used only for finite residue calculations.

\begin{definition}[Finite Signature]
\label{def:finite-signature}
For $t\ge0$, the \emph{finite signature} of a positive integer $n$ at depth $t$ is
\begin{equation}\label{eq:finite-signature}
 \Sigma_t(n)=\bigl(o_t(n),u_t(n)\bigr).
\end{equation}
For the formal residue $0$, put $\Sigma_t(0)=(0,0)$. Two sources belong to the same \emph{depth-$t$ coalescence class} if they have the same finite signature.
\end{definition}

Thus two positive sources lie in one depth-$t$ class when they have encountered the same number of odd inputs and have reached the same endpoint after the same number of shortcut steps. From that cut onward, their future shortcut trajectories coincide.

Finite dyadic transport describes how the signature pattern repeats across aligned dyadic blocks. Setting $n=2^tk+a$ with $0\le a<2^t$, \Cref{lem:finite-transport} gives
\begin{equation}\label{eq:sieve-signature-transport}
 \Sigma_t(2^tk+a) = \bigl(o_t(a),\,3^{o_t(a)}k+u_t(a)\bigr).
\end{equation}
For the residue $a$, \Cref{lem:endpoint-band} gives $0\le u_t(a)<3^{o_t(a)}$. Both statements concern only the first $t$ shortcut steps and require no termination assumption.

The same finite information appears in the ticker-tape construction. For a residue $a$, put $o=o_t(a)$ and $u=u_t(a)$. The family $2^tk+a$ has depth-$t$ endpoint $3^ok+u$. Its associated affine data may be expressed as $\Phi_t(a)=(3^o,u)$. Because $o\longmapsto3^o$ is injective, two residues have the same affine data if and only if they have the same finite signature.

The signature may also be expressed using the finite-path height or charge. At depth $t$, $H_t=t+o_t$ and $\lambda_t=t-2o_t$, so either quantity determines $o_t$. This implies that $(H_t,u_t)$ or $(\lambda_t,u_t)$ produces the same finite partition as $\Sigma_t$. The endpoint $u_t$ alone does not generally determine the class.

\subsection{Least Representatives at Successive Cuts}

At each depth, we retain the least positive source in every finite-signature class. To describe this consistently across all positive integers, it is useful to distinguish representatives inside one residue block from representatives on the full positive domain.

\begin{definition}[Finite and Global Representative Sets]
\label{def:signature-representatives}
For $t\ge0$, let $C_t$ contain the least residue in every finite-signature class represented in $\{0,1,\ldots,2^t-1\}$. On the positive integers, define
\begin{align}
 R_t      &= \{n\in\N: \text{there is no positive }m<n \text{ with } \Sigma_t(m)=\Sigma_t(n)\}, \label{eq:Rt-definition}\\
 R_\infty &= \bigcap_{t\ge0}R_t. \label{eq:Rinfty-definition}
\end{align}
We call the members of $R_t$ the \emph{depth-$t$ representatives}. The set $R_\infty$ consists of the sources that remain representatives at every finite depth; we call them the \emph{persistent representatives}.
\end{definition}

An \emph{aligned block} of length $2^t$ is an interval $[2^tk,2^t(k+1))$ with $k\ge0$. The finite transport formula shows that a signature identifies not only its residue-class data but also the aligned block containing its source.

\begin{theorem}[Periodic Finite Sieve]
\label{thm:periodic}
Two positive sources having the same depth-$t$ signature lie in the same aligned block of length $2^t$. Moreover,
\begin{equation}\label{eq:periodic-sieve}
 R_t = \{n\in\N:n\bmod2^t\in C_t\}, \qquad R_{t+1}\subseteq R_t.
\end{equation}
\end{theorem}

\begin{proof}
If $n=2^tk+a$ with $0\le a<2^t$, then from \eqref{eq:sieve-signature-transport}, $o_t(n)=o_t(a)$ and $u_t(n)=3^{o_t(a)}k+u_t(a)$. Since $0\le u_t(a)<3^{o_t(a)}$, we obtain
\[
 \left\lfloor \frac{u_t(n)}{3^{o_t(n)}} \right\rfloor = k.
\]
The signature determines the aligned block containing $n$.

Within a fixed aligned block, equality of signatures is equivalent to equality of the signatures of the corresponding residues, and their order is preserved. The formal residue $0$ forms a singleton signature class in the initial block, so excluding the nonpositive source $0$ does not alter any positive representative. Consequently,
\[
 R_t = \{n\in\N:n\bmod2^t\in C_t\}.
\]

Finally, suppose that a smaller positive source $m<n$ satisfies $\Sigma_t(m)=\Sigma_t(n)$. At depth $t$, the two sources have the same endpoint and the same accumulated odd count. Their next shortcut states must agree, and their odd-count increments at the next step agree. As a result, $\Sigma_{t+1}(m)=\Sigma_{t+1}(n)$ and once $n$ has ceased to be a representative, it cannot reappear at a later cut. Therefore $R_{t+1}\subseteq R_t$.
\end{proof}

The sets $C_t$ and $R_t$ serve different purposes. The set $C_t$ describes one residue block, whose ambient interval changes with $t$, so there is no reason for the sets $C_t$ themselves to be nested. The sets $R_t$, by contrast, are defined on the same positive domain for every depth and form a decreasing sequence:
\[
 R_0\supseteq R_1\supseteq R_2\supseteq\cdots.
\]

Equivalently, the finite-signature partition becomes coarser with increasing depth: classes may merge when previously different trajectories coalesce, but an existing class can never split. This monotonicity is what allows us to pass from finite-depth representatives to the limiting set $R_\infty$.

\subsection{Limiting Classes on Terminating Sources}

We now compare finite signatures with complete charge. The terminal cycle $1\to2\to1$ adds two divisions and one odd operation. Consequently, $E-2O$ is unchanged by one traversal of the cycle. More generally, a linear combination $\alpha E+\beta O$ is unchanged under terminal padding if and only if $2\alpha+\beta=0$. Up to multiplication by a constant, the charge is the linear combination of $E$ and $O$ preserved by terminal padding. The same invariance can be expressed at any finite cut.

\begin{lemma}[Charge Decomposition at a Fixed Cut]
\label{lem:rawcharge}
For $n\in\Tset$ and $t\ge0$,
\begin{equation}\label{eq:rawcharge}
 \lambda(n) = t-2o_t(n)+\lambda(u_t(n)).
\end{equation}
\end{lemma}

\begin{proof}
For every terminating state $x$,
\[
 \lambda(x) = 1-2\mathbf1_{\{x\text{ odd}\}} +\lambda(T(x)).
\]
The same relation holds at $x=1$ under the extended terminal-cycle convention, since $\lambda(1)=0$ and $\lambda(2)=1$. Summing along the first $t$ shortcut steps yields
\[
 \lambda(n) = t-2o_t(n)+\lambda(T^t(n)),
\]
which is \eqref{eq:rawcharge}.
\end{proof}

We can now identify when two terminating sources enter the same finite-signature class.

\begin{theorem}[Eventual Signature Equality]
\label{thm:eventual}
For $a,b\in\Tset$,
\begin{equation}\label{eq:eventual-signature}
 \lambda(a)=\lambda(b) \quad\Longleftrightarrow\quad \Sigma_t(a)=\Sigma_t(b) \text{ for some }t.
\end{equation}
If the signatures agree at one cut, then they agree at every later cut.
\end{theorem}

\begin{proof}
Suppose first that $\Sigma_t(a)=\Sigma_t(b)$. Then $o_t(a)=o_t(b)$ and $u_t(a)=u_t(b)$. Applying \Cref{lem:rawcharge} to both sources gives $\lambda(a)=\lambda(b)$.

Conversely, suppose $\lambda(a)=\lambda(b)=q$. Choose $K\ge\max\{O(a),O(b)\}$. Since $E(a)=q+2O(a)$ and  $E(b)=q+2O(b)$, extend the first-arrival trajectory of $a$ by $K-O(a)$ traversals of the terminal cycle, and similarly extend the trajectory of $b$ by $K-O(b)$ traversals. Both extended paths then have odd count $K$ and total shortcut length $t=q+2K$. At that cut both endpoints are $1$. This shows that $\Sigma_t(a)=\Sigma_t(b)=(K,1)$.

Once two signatures agree, the two sources have the same endpoint and accumulated odd count. Their future endpoints and odd-count increments are the same, so the signatures continue to agree at every later cut.
\end{proof}

Thus, on every fixed finite collection of terminating sources, the finite-signature classes eventually coincide with the complete charge classes restricted to that collection. The depth required may depend on the collection.

Combining this result with completed dyadic charge transport gives three equivalent descriptions of final coalescence inside a completed dyadic shell.

\begin{corollary}[Three Descriptions of Final Shell Coalescence]
\label{cor:three-final-shell-descriptions}
Let $N\ge1$ and $1\le a,b\le2^N$. Assume that $a$ and $b$ terminate and are $N$-complete, that $N\ge\max\{\lambda(a),\lambda(b)\}$, and that the lifted sources $2^N+a$ and $2^N+b$ terminate. Then the following are equivalent:
\begin{enumerate}[label=(\roman*)]
 \item the lifted sources have the same finite signature at some sufficiently large depth;
 \item
 \[
  \lambda(2^N+a)=\lambda(2^N+b);
 \]
 \item
 \[
  \lambda(a)+\lambda\!\left(2^{N-\lambda(a)}+1\right) = \lambda(b)+\lambda\!\left(2^{N-\lambda(b)}+1\right).
 \]
\end{enumerate}
We conclude that the final finite-signature classes inside a completed dyadic shell are the intersections of the actual $\lambda$-classes with that shell. Equal offset charges always select the same final shell class, while distinct offset charges can still merge when the corresponding anchor responses agree.
\end{corollary}

\begin{proof}
The equivalence of (i) and (ii) is \Cref{thm:eventual} applied to the terminating lifted sources. The equivalence of (ii) and (iii) is \Cref{prop:actual-shell-charge-classes}.
\end{proof}

\subsection{Persistent Representatives}

The preceding theorem identifies the limiting equivalence classes on terminating sources. Their least members can be identified with the $\lambda$-class records.

\begin{theorem}[Persistent Representatives and the Collatz Conjecture]
\label{thm:survivors}
The terminating persistent representatives are precisely the $\lambda$-class records:
\begin{equation}\label{eq:survivors}
 R_\infty\cap\Tset=\CR_\lambda.
\end{equation}
Furthermore,
\begin{equation}\label{eq:sieve-collatz}
 \Tset=\N \quad\Longleftrightarrow\quad R_\infty\subseteq\Tset \quad\Longleftrightarrow\quad R_\infty=\CR_\lambda.
\end{equation}
\end{theorem}

\begin{proof}
Let $n=\clambda(q)$. Suppose a smaller positive source $m<n$ shared one of its finite signatures. Since $n$ terminates, the common endpoint at that cut also terminates, so $m$ terminates. By \Cref{thm:eventual}, $\lambda(m)=\lambda(n)=q$, contradicting the minimality of $n$. Therefore every $\lambda$-class record belongs to $R_\infty$.

Conversely, let $n\in\Tset$ and suppose that $n$ is not the least source in its charge class. Then $c=\clambda(\lambda(n))<n$. By \Cref{thm:eventual}, there is a depth $t$ for which $\Sigma_t(c)=\Sigma_t(n)$. Hence $n\notin R_t$, and therefore $n\notin R_\infty$. This proves \eqref{eq:survivors}.

If every positive integer terminates, then $R_\infty=R_\infty\cap\Tset=\CR_\lambda$, so the other two statements in \eqref{eq:sieve-collatz} follow.

Conversely, suppose that some positive integer does not terminate, and let $b$ be the least such source. Every positive $m<b$ terminates. If one of these smaller sources shared a finite signature with $b$, then from the common endpoint onward their trajectories would coincide. Since the endpoint lies on the terminating trajectory of $m$, the trajectory of $b$ would also terminate, a contradiction. We can conclude that no smaller positive source ever shares a finite signature with $b$, and $b\in R_\infty\setminus\Tset$. Therefore neither $R_\infty\subseteq\Tset$ nor $R_\infty=\CR_\lambda$ can hold.
\end{proof}

The first identity in \eqref{eq:survivors} is unconditional: among terminating sources, the persistent representatives are the $\lambda$-class records. Identifying \emph{all} persistent representatives with those records is equivalent to the assertion that every positive integer terminates.

\subsection{A Quantitative Bound for Persistent Representatives}

\Cref{thm:survivors} identifies which terminating sources persist as representatives. We now ask how numerous such representatives can be. For a set $S\subseteq\N$, define the number of its elements less than or equal to $X$ by $S(X)=\#(S\cap[1,X])$. Its lower and upper natural densities are the lower and upper limits of $S(X)/X$; if they agree, their common value is the \emph{natural density} of $S$. The finite endpoint band supplies a quantitative bound on the number of depth-$t$ representatives.

\begin{theorem}[Sparse Persistent Representatives]
\label{thm:sparse-persistent}
Put
\begin{equation}\label{eq:beta-definition}
 \beta
 =
 \log_2(5/2)-\frac35\log_2(3/2).
\end{equation}
Then $\beta<1$ and
\begin{equation}\label{eq:persistent-power-bound}
 R_\infty(X)=O(X^\beta), \qquad \CR_\lambda(X)=O(X^\beta).
\end{equation}
Consequently, both sets have natural density zero.
\end{theorem}

\begin{proof}
Let $C_t$ be the set of least representatives of the depth-$t$ finite-signature classes in $\{0,\ldots,2^t-1\}$, as in Definition~\ref{def:signature-representatives}, and let $M_t=|C_t|$. For a fixed prefix odd count $o$, \Cref{lem:endpoint-band} gives $\displaystyle \binom{t}{o}$ residues having that odd count and at most $3^o$ possible endpoints. Therefore
\begin{equation}\label{eq:Mt-min-bound}
 M_t \le \sum_{o=0}^t \min\left\{ \binom{t}{o}, 3^o \right\}.
\end{equation}

Split the sum at $o=3t/5$, then for $o \le 3t/5$, use the endpoint bound:
\[
 \sum_{o\le3t/5}3^o \le \frac32\,3^{3t/5}.
\]
For $o > 3t/5$, use
\[
 \binom{t}{o} = (3/2)^{-o} \binom{t}{o}(3/2)^o \le (3/2)^{-3t/5} \binom{t}{o}(3/2)^o.
\]
It must therefore be the case that
\begin{align*}
 M_t & \le \frac32\,3^{3t/5} +(3/2)^{-3t/5} \sum_{o=0}^t \binom{t}{o}(3/2)^o\\
     & = \frac32\,3^{3t/5} +(3/2)^{-3t/5}(5/2)^t.
\end{align*}
The second exponential base is
\[
2^\beta=\frac{5/2}{(3/2)^{3/5}}.
\]
Moreover, $3^{3/5}<2^\beta<2$. Hence both terms are $O(2^{\beta t})$, so $M_t=O(2^{\beta t})$ with $\beta<1$.

Now choose $t$ so that $X<2^t\le2X$. Every persistent representative below $X$ belongs to $R_t$. Since all such sources lie in the initial block $[0,2^t)$, their residues are members of $C_t$. Therefore $R_\infty(X)\le M_t=O(X^\beta)$.

Finally, $\CR_\lambda = R_\infty\cap\Tset \subseteq R_\infty$ by \Cref{thm:survivors}, so $\CR_\lambda(X)=O(X^\beta)$ as well. Since $\beta<1$, both counting functions are $o(X)$, and both sets have natural density zero.
\end{proof}

The same power bound gives a stronger summability consequence:
\begin{equation}\label{eq:persistent-reciprocal-sum}
 \sum_{n\in R_\infty}\frac1n<\infty.
\end{equation}
Indeed, the contribution from $[2^j,2^{j+1})$ is $O\!\left(2^{-(1-\beta)j}\right)$, and these contributions form a convergent geometric series. The same conclusion holds for $\CR_\lambda\subseteq R_\infty$.

The representative count does not by itself control the number of boundaries between consecutive pieces of the finite classes. A single class may occur in several separated intervals, so one class can contribute more than one spatial boundary. The next section studies those boundaries and their relation to equal-height streaks.

%% file: 07StreakBreaksAndDensity.tex
\section{Signature Breaks, Streak Breaks, and Density}
\label{sec:streak-breaks}

The preceding section identifies the limiting finite-signature classes, on terminating sources, with the complete $\lambda$-classes. It also identifies the persistent representative of each such class with its $\lambda$-class record.

A least representative, however, records only the first occurrence of a class. The same class may disappear from a consecutive sequence of integers and then reappear later. To describe this spatial arrangement, we now record every position at which the finite signature changes from one integer to the next. We call such a position a \emph{signature break}.

This distinction separates two questions. Class records describe which source first represents each limiting class; signature breaks describe how those classes are arranged among consecutive integers. Dyadic height streaks depend on the latter arrangement.

\subsection{Signature Breaks in a Dyadic Shell}

Fix the dyadic shell $D_N=[2^N,2^{N+1})\cap\N$. Every source in this shell is expressed as $2^N+a$ where $0\le a<2^N$. We compare the lifted sources after $N$ shortcut steps.

\begin{definition}[Signature-Break Set in a Dyadic Shell]
\label{def:signature-break-shell}
For $N\ge1$, define
\begin{equation}\label{eq:SB-N}
 \SB_N = \{1\} \cup \left\{ 2\le a<2^N: \Sigma_N(2^N+a-1) \ne \Sigma_N(2^N+a) \right\}.
\end{equation}
Thus $\SB_N$ is a set of positive offsets. The offset $1$ marks the beginning of the positive-offset portion of the shell, while every later member marks a change from the preceding finite-signature class.
\end{definition}

The preceding definition is stated in terms of the lifted sources $2^N+a-1$ and $2^N+a$. Finite dyadic transport shows that, within a fixed shell, equality of their depth-$N$ signatures is determined entirely by the corresponding offsets $a-1$ and $a$. This shows that the shell boundary test can be expressed directly in terms of the offsets.

\begin{proposition}[Offset Description of Shell Breaks]
\label{prop:shell-break-offset}
For $2\le a<2^N$, one has
\begin{equation}\label{eq:shell-break-offset}
 a\in\SB_N \quad\Longleftrightarrow\quad \Sigma_N(a-1)\ne\Sigma_N(a).
\end{equation}
\end{proposition}

\begin{proof}
Set $\Sigma_N(a)=\bigl(o_N(a),u_N(a)\bigr)$. Finite dyadic transport gives $T^N(2^N+a) = 3^{o_N(a)}+u_N(a)$, with $0\le u_N(a)<3^{o_N(a)}$ by \Cref{lem:endpoint-band}. It follows that $T^N(2^N+a) \in [3^{o_N(a)},2\cdot3^{o_N(a)})$. These intervals are pairwise disjoint as the odd count varies. Therefore equality of the lifted endpoints is equivalent to equality of both $o_N(a)$ and $u_N(a)$. The same conclusion applies to the adjacent offset $a-1$, proving
\eqref{eq:shell-break-offset}.
\end{proof}

It is useful here to distinguish a class record used as an \emph{offset} from a class record that happens to occur as an actual source inside the shell. For a record family $\CR_X$, define
\[
 \CR_{X,N}^{\mathrm{off}} = \CR_X\cap[1,2^N)
\]
and
\[
 \CR_{X,N}^{\mathrm{act}} = \{a:1\le a<2^N,\ 2^N+a\in\CR_X\}.
\]
These two sets generally differ.

For example, under the completion hypotheses of \Cref{sec:dyadic-transport}, if $r_N<2^N$, then $r_N\in\CR_{\lambda,N}^{\mathrm{off}}$. If $r_N=2^N$, then $r_N$ is still a $\lambda$-class record under the same hypotheses, but it lies at the right endpoint excluded from $\CR_{\lambda,N}^{\mathrm{off}}$. This does not assert that the lifted source $2^N+r_N$ belongs to $\CR_\lambda$. The same charge class may also contribute several separate signature pieces in one shell even though it has only one class record.

\subsection{The Limiting Signature-Break Set}

For a fixed adjacent pair, finite-signature equality, once attained, is preserved at every greater depth. If $\Sigma_t(a-1)=\Sigma_t(a)$ at one depth $t$, then the two sources have the same endpoint and accumulated odd count at that cut. Their subsequent shortcut states and odd-count increments are identical, so $\Sigma_s(a-1)=\Sigma_s(a)$ for $s\ge t$.  This implies that a boundary may disappear as the cut deepens, but it cannot reappear.

This monotonicity suggests defining the limiting break set directly on the offsets, rather than by intersecting shell sets whose domains change with $N$.

\begin{definition}[Limiting Signature-Break Set]
\label{def:limiting-signature-break}
Define
\begin{equation}\label{eq:SB-limit}
 \SB = \{1\} \cup \left\{ a\ge2: \Sigma_t(a-1)\ne\Sigma_t(a) \text{ for every }t\ge0 \right\}.
\end{equation}
\end{definition}

Equivalently, for a fixed $a\ge2$, one has $ a\in\SB$ if and only if $a\in\SB_N$ for every sufficiently large $N$ for which $a<2^N$. The phrase ``sufficiently large'' is essential because the shell set $\SB_N$ is defined only for offsets below $2^N$. For terminating adjacent offsets, the limiting set has a simple description.

\begin{proposition}[Charge Description of the Limiting Break Set]
\label{prop:SB-charge-change}
If $a\ge2$ and both $a-1$ and $a$ terminate, then
\begin{equation}\label{eq:SB-charge-change}
 a\in\SB
 \quad\Longleftrightarrow\quad
 \lambda(a-1)\ne\lambda(a).
\end{equation}
Consequently, under the Collatz conjecture,
\begin{equation}\label{eq:SB-lambda-change}
 \SB = \{1\} \cup \{a\ge2:\lambda(a-1)\ne\lambda(a)\}.
\end{equation}
\end{proposition}

\begin{proof}
If $\lambda(a-1)=\lambda(a)$, then \Cref{thm:eventual} gives a finite depth at which the two signatures agree. They agree at every later depth, so $a\notin\SB$.

Conversely, if the complete charges differ, then the two terminating sources cannot have equal finite signatures at any depth, again by \Cref{thm:eventual}. We conclude that $a\in\SB$.
\end{proof}

The relation between class records and signature breaks is especially clean in the charge column. Every $\lambda$-class record begins a new consecutive piece of its charge class. Indeed, let $c=\clambda(q)>1$. If $c\notin\SB$, then $\Sigma_t(c-1)=\Sigma_t(c)$ for some finite depth $t$. Since $c$ terminates, this equality forces $c-1$ to terminate as well. By \Cref{thm:eventual}, the two sources then have the same complete charge, so $\lambda(c-1)=\lambda(c)=q$, contradicting the minimality of $c$, giving $\CR_\lambda\subseteq\SB$.

Combining this observation with the delay-record hierarchy gives
\begin{equation}\label{eq:lambda-four-level-chain}
 \DR_\lambda \subsetneq \CR_\lambda^{\le0} \subsetneq \CR_\lambda \subsetneq \SB.
\end{equation}
The final inclusion is strict; for example, $7\in\SB$ because $\lambda(6)=2\ne1=\lambda(7)$, whereas $7\notin\CR_\lambda$ because $c_\lambda(1)=2$. Thus, a return can create a new signature break without creating a new class record.

Furthermore, the other class-record families should not be inserted into this chain. For example, $5\in\CR_O\cap\CR_H$, but $\lambda(4)=\lambda(5)=2$, so $5\notin\SB$. We may infer that the limiting signature boundaries are naturally tied to complete charge classes, not to every class-record family.

For terminating adjacent sources, the bounds-paper comparison with height is
\[
 H(n)=H(n+1) \quad\Longrightarrow\quad \lambda(n)=\lambda(n+1).
\]
The converse holds except at the three pairs $(2,3)$, $(4,5)$, and $(5,6)$. This implies that apart from these three small exceptions, a limiting signature break is the same as a boundary between unequal adjacent heights.

\subsection{Completed Adjacent Boundaries and Later Returns}

The first-break theorem of \Cref{sec:dyadic-transport} concerns the first departure from an anchored streak. The same completed transport formula can be applied to any adjacent pair of offsets.

\begin{theorem}[Completed Adjacent Boundary Test]
\label{thm:exact-adjacent-boundary}
Let $N\ge1$ and $2\le a\le2^N$. Suppose that $a-1$ and $a$ terminate and are both $N$-complete, and suppose that the two lifted sources also terminate. Set $q$, $d$, and $j$ as follows:
\[
 q = \min\{\lambda(a-1),\lambda(a)\}, \quad d = |\lambda(a)-\lambda(a-1)|,
 \quad j=N-q.
\]
If $j\ge d$, then $H(2^N+a)\ne H(2^N+a-1)$ if and only if
\begin{equation}\label{eq:SB-bound-G}
 G_1(j)\ne G_1(j-d).
\end{equation}
Equivalently,
\begin{equation}\label{eq:SB-bound-H}
 H(2^j+1)\ne H(2^j+2^d),
\end{equation}
or
\begin{equation}\label{eq:SB-bound-difference}
 H(2^j+1)-H(2^{j-d}+1)\ne d.
\end{equation}
\end{theorem}

\begin{proof}
Order the two charges as $q$ and $q+d$. By \Cref{lem:exact-dyadic-transport}, the corresponding lifted heights are $N+G_1(N-q)$ and $N+G_1(N-q-d)$. Since $j=N-q$, these are unequal if and only if $G_1(j)\ne G_1(j-d)$, which proves \eqref{eq:SB-bound-G}.

Using $G_1(k)=H(2^k+1)-k$ gives $H(2^j+1)-H(2^{j-d}+1)\ne d$, which is \eqref{eq:SB-bound-difference}. Finally, $2^j+2^d = 2^d(2^{j-d}+1)$, so $H(2^j+2^d) = d+H(2^{j-d}+1)$. This gives the equivalent form \eqref{eq:SB-bound-H}.
\end{proof}

A first departure from an anchor streak must occur at the first representative of its charge class when the hypotheses of the class-record reduction hold. A later boundary need not.

The first eight complete charges are
\[
\begin{array}{c|rrrrrrrr}
  a                   &1 &2 &3 &4 &5 &6 &7 &8 \\ \hhline{=========}
 \lambda(a)           &0 &1 &1 &2 &2 &2 &1 &3 \\
 \clambda(\lambda(a)) &1 &2 &2 &4 &4 &4 &2 &8.
\end{array}
\]
At $N=10$, the corresponding lifted heights are
\[
\begin{array}{c|rrrrrrrr}
        a  &1  &2  &3  &4   &5   &6   &7   &8\\ \hhline{=========}
 H(1024+a) &36 &36 &36 &124 &124 &124 &36  &124.
\end{array}
\]

So offset $7$ begins a new consecutive equal-height piece even though $7\ne\clambda(\lambda(7))$. Its charge is $\lambda(7)=1$, whose class record is $2$. The charge-$1$ class represented at offset $2$ has  returned after the intervening charge-$2$ class.

This example illustrates why class records alone cannot describe all streak boundaries.

\subsection{Computational Realization of Verified \texorpdfstring{$\lambda$}{lambda}-Class Records}
\label{subsec:lambda-break-realization}

The theory above gives one direction of the relationship between dyadic anchor streaks and charge-class records: under the completion hypotheses of \Cref{cor:first-break-class-record}, a first breaking offset must be a $\lambda$-class record. A finite computation gives strong evidence in the opposite direction. In the verified record table used for this paper, every listed nontrivial $\lambda$-class record occurs as the first breaking offset of at least one dyadic anchor streak with $0\le N\le100\a000$.

The dataset contains $385$ listed records, whose listed charges have minimum $-322$ and maximum $65$. The trivial class record $\clambda(0)=1$ is omitted because offset $1$ begins the anchored streak rather than breaking it. Table~\ref{tab:lambda-break-summary} summarizes the computation, and Appendix~\ref{app:lambda-record-table} gives the complete record-by-record list.

\begin{table}[H]
\centering
\caption{Observed realization of the listed nontrivial $\lambda$-class records as first breaking offsets of dyadic anchor streaks. The computation covers $0\le N\le100\a000$.}
\label{tab:lambda-break-summary}
\begin{tabular}{@{\hspace{0.2cm}}lr@{\hspace{0.2cm}}}
\toprule
Quantity                                           & Value\\\hhline{==}
                                                   &  \\[-10pt]
Dyadic exponents examined                          & $0\le N\le100\a000$\\
Listed nontrivial $\lambda$-class records          & $385$\\
Listed records occurring as first breaks           & $385$\\
Minimum and maximum listed charges                 & $-322\le q\le65$\\
Dyadic streaks determined by the listed records    & $64\a684$\\
Fraction of examined exponents determined          & $64.683\%$\\
Exponents not classified by the listed records     & $35\a317$\\
Latest first appearance                            & $N=43\a851$\\
Record first appearing there                       & $\clambda(-104)=402\a769\a835$\\
Counts of that record                              & $(H,E,O)=(856,536,320)$\\
\bottomrule
\end{tabular}
\end{table}

The striking point is the equality of the second and third record counts: every one of the $385$ listed nontrivial $\lambda$-class records is attained as a first dyadic-anchor break somewhere in the computed range. This tells us that the class records appearing in the theory are not merely minima of the charge statistic; every verified record in this finite table occurs concretely in the streak problem.

The same records account for $64\a684$ of the $100\a001$ examined exponents, or approximately
\[
 \frac{64\a684}{100\a001}\approx0.64683.
\]
The remaining exponents do not by themselves contradict the class-record description; they are simply not classified by the finite record list used. Additional verified negative-charge records can be tested against the already computed dyadic data and may resolve further exponents without extending the dyadic range.  A project is currently underway to locate more $\lambda$-class records to determine more dyadic anchor streak breaks.

This evidence should be distinguished from a converse theorem. The present theory proves that a first break is a $\lambda$-class record under the stated completion hypotheses; the computation shows that every listed verified nontrivial record is attained as a first break somewhere in the tested range. Whether every attained nontrivial $\lambda$-class record must occur as a dyadic-anchor first break remains a separate question.

\subsection{Recurrent Height Breaks}

The limiting signature-break set records the boundaries that persist through arbitrarily deep finite-signature comparisons. The corresponding lifted height boundary for a fixed adjacent offset need not occur in every sufficiently large shell. If the lifted sources terminate for all sufficiently large shell exponents, however, an unequal-charge terminating pair produces lifted height breaks infinitely often.

\begin{theorem}[Recurrent Height Break for a Terminating Pair]
\label{thm:recurrent-height-break-pair}
Let $a\ge2$, and suppose that both $a-1$ and $a$ terminate.

If $\lambda(a-1)=\lambda(a)$, then $H(2^N+a-1)=H(2^N+a)$ for every sufficiently large $N$ for which both lifted sources terminate.

If $\lambda(a-1)\ne\lambda(a)$ and both lifted sources $2^N+a-1$ and $2^N+a$ terminate for every sufficiently large $N$, then $H(2^N+a-1)\ne H(2^N+a)$ for infinitely many $N$.
\end{theorem}

\begin{proof}
Since both offsets terminate, they are $N$-complete for all sufficiently large $N$.

If their charges are equal, completed transport gives
\[
 H(2^N+a-1) = N+G_1(N-\lambda(a-1))
\]
and
\[
 H(2^N+a) = N+G_1(N-\lambda(a)).
\]
The two expressions are equal whenever both lifted heights are defined.

Now suppose that the charges differ. Put $q = \min\{\lambda(a-1),\lambda(a)\}$, $d = |\lambda(a)-\lambda(a-1)|>0$, and $j=N-q$. For all sufficiently large $N$, the completion hypotheses and $j\ge d$ hold.

Suppose, toward a contradiction, that the lifted heights were equal for every sufficiently large admissible $N$. By \Cref{thm:exact-adjacent-boundary}, this would give $G_1(j)=G_1(j-d)$ for every sufficiently large corresponding $j$. As a result, $G_1$ would eventually be periodic with period $d$ and bounded on that tail.

But $G_1(j)=H(2^j+1)-j$ is unbounded. During the first $j$ shortcut steps of $2^j+1$, finite dyadic transport with offset $1$ shows that the parity pattern agrees with the extended terminal cycle of $1$. It follows that these $j$ shortcut steps contain $\ceil{j/2}$ odd inputs and must contribute at least $ j+\ceil{j/2}$ ordinary Collatz operations, and $G_1(j)\ge\ceil{j/2}$. This contradiction proves that, under the stated eventual-termination hypothesis, unequal-charge adjacent offsets yield lifted height breaks for infinitely many shell exponents.
\end{proof}

Under the Collatz conjecture, every lifted source in the preceding theorem terminates. We therefore obtain the global form.

\begin{corollary}[Limsup of Dyadic Height Breaks]
\label{cor:height-break-limsup}
Assume the Collatz conjecture. Then
\begin{equation}\label{eq:height-break-limsup}
 \limsup_{N\to\infty} \{a\ge2: H(2^N+a)\ne H(2^N+a-1)\} = \SB\setminus\{1\}.
\end{equation}
\end{corollary}

\begin{proof}
By \Cref{prop:SB-charge-change}, the offsets in $\SB\setminus\{1\}$ are the adjacent pairs with unequal complete charge. The conclusion now follows from
\Cref{thm:recurrent-height-break-pair}.
\end{proof}

As a consequence of this corollary, we see that the quantity that persists across sufficiently deep shells is the limiting charge partition, together with its boundary set $\SB$; the height-boundary pattern in an individual dyadic shell may still vary with $N$.

\subsection{Density of Signature Breaks and Equal-Height Streaks}

We now ask how frequently finite and limiting signature boundaries occur.

For one period of the depth-$t$ finite-signature pattern, define
\begin{equation}\label{eq:gt-definition}
 g_t = 2^{-t} \#\left\{ 0\le a<2^t: \Sigma_t(a)=\Sigma_t(a+1) \right\}.
\end{equation}
The final comparison is with the actual integer $2^t$, not with the formal residue $0$.

Said Duran proves in ~\cite{SaidDuranGao2026} that, without assuming termination,
\begin{equation}\label{eq:duran-density}
 g_t \longrightarrow 1.
\end{equation}

The number of finite-signature boundaries in one period is $2^t(1-g_t)$, up to the fixed convention of whether the first position of the period is counted as a break. By
\Cref{prop:shell-break-offset}, the same boundary pattern occurs among the corresponding offsets in a dyadic shell. Hence
\begin{equation}\label{eq:SB-density-zero}
 \frac{|\SB_t|}{2^t} \longrightarrow 0,
\end{equation}
and the starts of consecutive finite-signature pieces occupy a vanishing proportion of each dyadic shell.

To pass from the finite-depth boundary sets to the fixed limiting set, for each $t\ge0$ define
\[
\mathcal B_t=\{1\}\cup\{a\ge2:\Sigma_t(a-1)\ne\Sigma_t(a)\}.
\]
Apart from the fixed convention at the initial position, finite-signature transport gives a boundary pattern of period $2^t$. This shows that $\mathcal B_t$ has natural density $1-g_t$. Moreover, by definition of the limiting break set, $\SB\subseteq\mathcal B_t$ for every $t$. Therefore
\[
\overline d(\SB)\le d(\mathcal B_t)=1-g_t.
\]
Since $g_t\to1$, it follows that $\overline d(\SB)=0$. We conclude that $\SB$ has natural density zero.

This density statement is different from the power bound proved in Section~\ref{sec:signatures}. There we counted only the least persistent representative of each limiting class. Here every later return to an already represented class creates another boundary and is counted again. The two results measure different aspects of the same limiting partition.

As noted above, apart from the three exceptional adjacent pairs, complete-height boundaries coincide with limiting charge boundaries for terminating sources. Said Duran's finite-coalescence theorem  gives density one of adjacent equal heights whenever the terminating set has density one. In particular, under the Collatz conjecture,
\[
 \frac{1}{2^N} \#\left\{ 2^N\le n<2^{N+1}-1: H(n)=H(n+1) \right\} \longrightarrow1.
\]

The same argument extends from adjacent pairs to any fixed finite block.

\begin{corollary}[Fixed-Length Equal-Height Blocks]
\label{cor:fixed-length-density}
Assume that the terminating set has natural density one. Fix $ L\ge2$. Then the starting positions $n$ for which $n,n+1,\ldots,n+L-1$ all terminate and have one common height have natural density one. The same conclusion holds shellwise:
the proportion of such starting positions in $ [2^N,2^{N+1})$ tends to one as $N\to\infty$.
\end{corollary}

\begin{proof}
For a block $n,n+1,\ldots,n+L-1$ to fail to have one common finite height, either at least one of its members is nonterminating or at least one of its $L-1$ adjacent edges is a finite-height boundary.

Under density-one termination, the first set of starting positions has density zero. For each fixed adjacent position inside the block, Said Duran's result and the charge-height comparison show that the corresponding height-boundary set also has density zero. A finite union of density-zero sets has density zero. Hence the complementary set of length-$L$ equal-height blocks has density one.
\end{proof}

We now arrive at two complementary descriptions of the limiting class structure. A $\lambda$-class record marks the least positive member of a limiting charge class. The set $\SB$ marks the beginning of every consecutive piece of every such class, including later returns to a class already encountered.

Both sets are sparse, but for different reasons. The persistent representative set satisfies the power bound of Section~\ref{sec:signatures}, while the signature-break density follows from the density-one finite-coalescence theorem. Under density-one termination, the interiors of the resulting equal-height streaks occupy density one.

Class records and signature breaks describe different features of the same limiting partition: the former identify the first representatives of its classes, while the latter record their spatial arrangement among consecutive integers.

%% file: 08Conclusion.tex
\section{Conclusion and Open Directions}\label{sec:conclusion}

The relationship between dyadic anchor streaks and Collatz charge classes can be viewed through three complementary descriptions. The first is geometric. The shell-counting identity
\[
 \lambda(n)=j(n)-\sigma(n)
\]
interprets the charge as the difference between the starting dyadic shell and the number of shell-preserving odd shortcut steps along the first-arrival trajectory. Finite dyadic transport then connects this offset statistic with the anchored source $2^N+m$. Once an offset has entered the terminal cycle by shortcut step $N$, the anchored height depends on the offset through its complete charge. If the first breaking offset satisfies $E(r_N)\le N+1$, then it must be the least source attaining its charge and therefore a $\lambda$-class record. The division-count envelope provides a uniform way to verify the bound $E(m)\le N+1$ across a prescribed range of offsets before the first break is known.

The second description concerns the structure of the charge classes themselves. The charge frontier
\[
 \ell_k = \min\{\lambda(n):n\in\Tset,\ O(n)\le k\}
\]
can remain constant or decrease by one as the allowed odd count increases. If an attained negative charge $L$ first occurs at $k=\kappa(L)$, then its least representative has
\[
 O=k,\qquad E=2k+L,\qquad H=3k+L,
\]
and, by the class-record hierarchy recalled from
\cite{NikzadFrinkleBagherzadeh2026}, is simultaneously an odd-count, division-count, height, and charge class record at the corresponding values. The same frontier determines the least sources reaching the canonical endpoints $3^k+1$, while congruence conditions and the $3$-adic valuation of $\clambda(L)+1$ force certain consecutive frontier drops.

The third description comes from finite signatures. At shortcut depth $t$, the pair $\Sigma_t(n)=\bigl(o_t(n),T^t(n)\bigr)$ records the prefix odd count and the endpoint after $t$ shortcut steps. These signatures define periodic finite coalescence classes. As the depth increases, classes may merge but cannot split. On terminating sources, two integers eventually have the same finite signature if and only if they have the same complete charge. The terminating sources that remain least representatives at every finite depth are the $\lambda$-class records. The finite endpoint count further gives $\CR_\lambda(X)=O(X^\beta)$ for an explicit $\beta<1$, so the class-record set has natural density zero.

Least representatives do not, however, describe the full spatial arrangement of the limiting classes. A charge class may appear in one consecutive piece, be interrupted by another class, and then reappear later. Signature breaks record the beginning of every such consecutive piece. For terminating adjacent sources,
\[
 a\in\SB \quad\Longleftrightarrow\quad \lambda(a-1)\ne\lambda(a).
\]
Thus the natural record-to-boundary chain is
\[
 \DR_\lambda \subsetneq \CR_\lambda^{\le0} \subsetneq \CR_\lambda \subsetneq \SB.
\]
These sets describe progressively less restrictive events: a new running minimum of charge, the first representative of an attained nonpositive charge class, the first representative of any attained charge class, and the beginning of any consecutive piece of a charge class.

Completed adjacent offsets can also be compared through the dyadic height slice $G_1$. This provides a test for when neighboring completed offsets yield different anchored heights. For a terminating adjacent pair, equal complete charge gives equal lifted height for every sufficiently large shell in which both lifted sources terminate. If the lifted sources terminate for all sufficiently large shell exponents, unequal complete charge forces a lifted height boundary to recur infinitely often. Under the Collatz conjecture, this identifies the limsup of the dyadic height-boundary sets with the limiting signature-break set, apart from the initial offset convention.

The density results give a complementary global picture. Said Duran's finite-coalescence theorem implies that the proportion of finite signature breaks tends to zero as the shortcut depth increases. The periodic finite-depth boundary sets then give density bounds for the limiting signature-break set, showing that $\SB$ itself has natural density zero. For terminating adjacent sources, equal height always implies equal charge, while equal charge implies equal height except at $(2,3)$, $(4,5)$, and $(5,6)$. These finitely many exceptions do not affect density statements. Consequently, under density-one termination, the starting positions of fixed-length equal-height blocks have density one. Sparse class representatives, sparse class boundaries, and large equal-height interiors are compatible features of the same limiting structure.

Several questions remain open. The $N$-completion condition is sufficient for the class-representative reduction and the completed adjacent-boundary test, but it is not necessary. A stronger description of offsets satisfying $E(m)>N+1$ could extend the charge-class reduction beyond the terminal-cycle regime and account for verified first breaks that remain $\lambda$-class records even when the present pointwise completion condition fails.

The full behavior of the charge frontier is also unresolved. The forced-run formula determines certain consecutive drops, but it does not decide whether every negative charge is attained, whether $\ell_k\longrightarrow-\infty$, or whether every attained nonpositive plateau eventually ends.

The density results leave a different question unanswered. They show that class representatives and class boundaries are sparse, but they do not yet give a quantitative description of how many separated pieces a single charge class occupies inside a growing dyadic shell, nor of the distribution of the lengths of those pieces. Understanding that spatial structure may provide a finer connection between the charge partition and the observed distribution of Collatz height streaks.

The main theme of the paper is a distinction among three levels of structure. Shell counting gives the charge a geometric interpretation. The charge frontier and class-record hierarchy identify the least representatives of the attained charge classes. Finite signatures recover those classes from finite trajectory data and reveal the spatial boundaries between their consecutive pieces. Dyadic anchor streaks connect these viewpoints: when the first breaking offset satisfies $E(r_N)\le N+1$, it is a $\lambda$-class record, while later boundaries reflect the broader arrangement of the limiting charge classes.

%% file: AppendixLambdaBreakCoverage.tex
\clearpage
\appendix

\titleformat{\section}
  {\normalfont\Large\bfseries}
  {}
  {0pt}
  {}

\section{Appendix: Observed Dyadic-Anchor Realizations of Listed
\texorpdfstring{$\lambda$}{lambda}-Class Records}
\label{app:lambda-record-table}

For each listed nontrivial source $\clambda(q)$, Table~\ref{tab:lambda-record-first-exponents} gives the associated operation counts, the least and greatest exponents $0\le N\le100\a000$ for which that source appears as the first breaking offset of a dyadic anchor streak, and the total number of such occurrences. The first-exponent column records the earliest observed realization of each listed $\lambda$-class record in this finite range. The last-exponent and use-count columns distinguish records that appear only rarely from those that recur as first breaks across a substantial portion of the computed data.

The table contains the same $385$ records summarized in \Cref{tab:lambda-break-summary}. The trivial record $\clambda(0)=1$ is omitted because offset $1$ is the beginning of the positive-offset anchor streak, not a breaking offset. These observations are computational evidence and do not assert that every possible future $\lambda$-class record must occur as a first break.

\begingroup
\input{lambda_class_records_longtable}
\endgroup

%% file: lambda_class_records_longtable.tex
\setlength{\tabcolsep}{3.2pt}
\renewcommand{\arraystretch}{1.08}
\begin{longtable}{r r r r r r r r r}
\caption{Observed dyadic-anchor realizations of the listed nontrivial $\lambda$-class records. The observations cover $0\le N\le100\a000$; ``uses'' is the number of exponents in that range whose first breaking offset is the listed source.}\label{tab:lambda-record-first-exponents}\\
\toprule
Index & $c_\lambda(q)$ & $q$ & $H$ & $E$ & $O$ & First $N$ & Last $N$ & Uses\\ \hhline{=========}
\endfirsthead
\multicolumn{9}{c}{\tablename\ \thetable\ (continued)}\\
\toprule
Index & $c_\lambda(q)$ & $q$ & $H$ & $E$ & $O$ & First $N$ & Last $N$ & Uses\\ \hhline{=========}
\endhead
\midrule
\multicolumn{9}{c}{Continued on next page}\\
\endfoot
\bottomrule
\endlastfoot
0 & 2 & 1 & 1 & 1 & 0 & 0 & 99\a291 & 3\a326\\
1 & 4 & 2 & 2 & 2 & 0 & 6 & 99\a292 & 2\a437\\
2 & 8 & 3 & 3 & 3 & 0 & 17 & 99\a293 & 1\a642\\
3 & 16 & 4 & 4 & 4 & 0 & 18 & 99\a294 & 1\a447\\
4 & 27 & -12 & 111 & 70 & 41 & 25 & 99\a270 & 3\a640\\
5 & 31 & -11 & 106 & 67 & 39 & 19 & 99\a261 & 830\\
6 & 32 & 5 & 5 & 5 & 0 & 69 & 99\a295 & 598\\
7 & 47 & -10 & 104 & 66 & 38 & 78 & 99\a262 & 608\\
8 & 64 & 6 & 6 & 6 & 0 & 70 & 99\a296 & 534\\
9 & 71 & -9 & 102 & 65 & 37 & 185 & 99\a255 & 399\\
10 & 91 & -7 & 92 & 59 & 33 & 146 & 99\a257 & 470\\
11 & 103 & -6 & 87 & 56 & 31 & 170 & 99\a258 & 245\\
12 & 107 & -8 & 100 & 64 & 36 & 419 & 96\a323 & 87\\
13 & 111 & -3 & 69 & 45 & 24 & 530 & 99\a287 & 253\\
14 & 128 & 7 & 7 & 7 & 0 & 297 & 99\a297 & 376\\
15 & 155 & -5 & 85 & 55 & 30 & 529 & 99\a215 & 108\\
16 & 167 & -2 & 67 & 44 & 23 & 1\a128 & 99\a288 & 106\\
17 & 175 & -4 & 80 & 52 & 28 & 2\a352 & 91\a479 & 40\\
18 & 251 & -1 & 65 & 43 & 22 & 2\a403 & 91\a482 & 35\\
19 & 256 & 8 & 8 & 8 & 0 & 298 & 99\a298 & 330\\
20 & 327 & -13 & 143 & 91 & 52 & 334 & 99\a250 & 319\\
21 & 512 & 9 & 9 & 9 & 0 & 299 & 99\a299 & 316\\
22 & 703 & -16 & 170 & 108 & 62 & 331 & 99\a248 & 618\\
23 & 871 & -17 & 178 & 113 & 65 & 330 & 99\a246 & 326\\
24 & 1\a024 & 10 & 10 & 10 & 0 & 300 & 99\a300 & 275\\
25 & 1\a055 & -15 & 168 & 107 & 61 & 519 & 99\a249 & 152\\
26 & 1\a215 & -14 & 163 & 104 & 59 & 1\a390 & 96\a317 & 57\\
27 & 2\a048 & 11 & 11 & 11 & 0 & 301 & 99\a301 & 267\\
28 & 2\a463 & -20 & 208 & 132 & 76 & 327 & 99\a244 & 538\\
29 & 2\a919 & -21 & 216 & 137 & 79 & 326 & 99\a242 & 289\\
30 & 3\a175 & -18 & 198 & 126 & 72 & 515 & 99\a245 & 134\\
31 & 3\a695 & -19 & 206 & 131 & 75 & 1\a385 & 96\a312 & 53\\
32 & 3\a711 & -24 & 237 & 150 & 87 & 323 & 99\a240 & 510\\
33 & 4\a096 & 12 & 12 & 12 & 0 & 302 & 99\a302 & 238\\
34 & 5\a567 & -23 & 235 & 149 & 86 & 324 & 99\a241 & 163\\
35 & 6\a171 & -27 & 261 & 165 & 96 & 320 & 99\a237 & 508\\
36 & 6\a943 & -26 & 256 & 162 & 94 & 321 & 99\a238 & 161\\
37 & 7\a963 & -25 & 251 & 159 & 92 & 1\a379 & 96\a258 & 48\\
38 & 8\a192 & 13 & 13 & 13 & 0 & 303 & 99\a303 & 227\\
39 & 8\a351 & -22 & 233 & 148 & 85 & 2\a197 & 91\a461 & 27\\
40 & 13\a255 & -28 & 275 & 174 & 101 & 319 & 99\a235 & 219\\
41 & 16\a384 & 14 & 14 & 14 & 0 & 304 & 99\a304 & 219\\
42 & 26\a623 & -32 & 307 & 194 & 113 & 315 & 99\a147 & 533\\
43 & 32\a768 & 15 & 15 & 15 & 0 & 305 & 99\a305 & 209\\
44 & 35\a655 & -34 & 323 & 204 & 119 & 313 & 99\a144 & 433\\
45 & 37\a503 & -31 & 305 & 193 & 112 & 503 & 99\a148 & 107\\
46 & 48\a927 & -29 & 295 & 187 & 108 & 504 & 95\a968 & 80\\
47 & 52\a527 & -36 & 339 & 214 & 125 & 311 & 99\a142 & 363\\
48 & 53\a483 & -33 & 321 & 203 & 118 & 2\a042 & 96\a250 & 40\\
49 & 56\a255 & -30 & 303 & 192 & 111 & 3\a294 & 91\a453 & 24\\
50 & 60\a975 & -35 & 334 & 211 & 123 & 312 & 96\a248 & 67\\
51 & 65\a536 & 16 & 16 & 16 & 0 & 306 & 99\a306 & 200\\
52 & 77\a031 & -37 & 350 & 221 & 129 & 310 & 99\a140 & 197\\
53 & 131\a072 & 17 & 17 & 17 & 0 & 307 & 99\a307 & 197\\
54 & 142\a587 & -40 & 374 & 236 & 138 & 309 & 99\a139 & 402\\
55 & 150\a015 & -39 & 369 & 233 & 136 & 308 & 96\a244 & 131\\
56 & 156\a159 & -41 & 382 & 241 & 141 & 492 & 99\a136 & 190\\
57 & 180\a463 & -38 & 364 & 230 & 134 & 2\a037 & 96\a245 & 38\\
58 & 230\a631 & -50 & 442 & 278 & 164 & 483 & 99\a134 & 832\\
59 & 262\a144 & 18 & 18 & 18 & 0 & 464 & 99\a308 & 182\\
60 & 263\a103 & -44 & 406 & 256 & 150 & 489 & 99\a135 & 208\\
61 & 345\a947 & -49 & 440 & 277 & 163 & 485 & 99\a130 & 179\\
62 & 376\a603 & -46 & 422 & 266 & 156 & 487 & 99\a132 & 158\\
63 & 389\a191 & -48 & 435 & 274 & 161 & 486 & 96\a240 & 111\\
64 & 394\a655 & -43 & 404 & 255 & 149 & 491 & 93\a809 & 45\\
65 & 423\a679 & -45 & 417 & 263 & 154 & 3\a279 & 91\a438 & 22\\
66 & 438\a699 & -42 & 399 & 252 & 147 & 4\a818 & 91\a441 & 14\\
67 & 511\a935 & -53 & 469 & 295 & 174 & 480 & 99\a126 & 367\\
68 & 524\a288 & 19 & 19 & 19 & 0 & 465 & 99\a309 & 172\\
69 & 583\a787 & -47 & 433 & 273 & 160 & 3\a277 & 96\a236 & 29\\
70 & 626\a331 & -59 & 508 & 319 & 189 & 474 & 99\a120 & 625\\
71 & 704\a623 & -58 & 503 & 316 & 187 & 476 & 99\a121 & 175\\
72 & 767\a903 & -52 & 467 & 294 & 173 & 482 & 96\a231 & 66\\
73 & 837\a799 & -61 & 524 & 329 & 195 & 472 & 99\a123 & 360\\
74 & 1\a003\a263 & -55 & 488 & 307 & 181 & 478 & 96\a837 & 103\\
75 & 1\a048\a576 & 20 & 20 & 20 & 0 & 466 & 99\a310 & 166\\
76 & 1\a056\a935 & -57 & 501 & 315 & 186 & 477 & 95\a941 & 67\\
77 & 1\a151\a855 & -51 & 465 & 293 & 172 & 4\a809 & 91\a432 & 10\\
78 & 1\a256\a699 & -60 & 522 & 328 & 194 & 3\a264 & 96\a223 & 56\\
79 & 1\a504\a895 & -54 & 486 & 306 & 180 & 4\a349 & 91\a429 & 18\\
80 & 1\a585\a403 & -56 & 499 & 314 & 185 & 3\a268 & 91\a427 & 21\\
81 & 1\a723\a519 & -65 & 556 & 349 & 207 & 468 & 99\a114 & 415\\
82 & 2\a097\a152 & 21 & 21 & 21 & 0 & 467 & 99\a311 & 164\\
83 & 2\a585\a279 & -64 & 554 & 348 & 206 & 470 & 99\a115 & 118\\
84 & 2\a725\a659 & -63 & 549 & 345 & 204 & 471 & 96\a220 & 90\\
85 & 3\a066\a367 & -62 & 544 & 342 & 202 & 3\a262 & 96\a221 & 34\\
86 & 3\a542\a887 & -68 & 583 & 366 & 217 & 643 & 99\a111 & 332\\
87 & 3\a732\a423 & -70 & 596 & 374 & 222 & 641 & 99\a108 & 314\\
88 & 4\a194\a304 & 22 & 22 & 22 & 0 & 624 & 99\a312 & 161\\
89 & 4\a637\a979 & -66 & 573 & 360 & 213 & 1\a877 & 95\a931 & 64\\
90 & 5\a314\a331 & -67 & 581 & 365 & 216 & 3\a257 & 96\a216 & 34\\
91 & 5\a598\a635 & -69 & 594 & 373 & 221 & 3\a255 & 96\a214 & 56\\
92 & 5\a649\a499 & -72 & 612 & 384 & 228 & 639 & 99\a106 & 264\\
93 & 6\a355\a687 & -71 & 607 & 381 & 226 & 3\a253 & 96\a212 & 56\\
94 & 6\a649\a279 & -80 & 664 & 416 & 248 & 631 & 99\a104 & 656\\
95 & 6\a674\a175 & -73 & 620 & 389 & 231 & 638 & 96\a210 & 87\\
96 & 8\a388\a608 & 23 & 23 & 23 & 0 & 625 & 99\a313 & 157\\
97 & 8\a400\a511 & -83 & 685 & 429 & 256 & 628 & 99\a101 & 475\\
98 & 9\a973\a919 & -79 & 662 & 415 & 247 & 633 & 96\a815 & 113\\
99 & 10\a507\a503 & -81 & 675 & 423 & 252 & 630 & 99\a102 & 120\\
100 & 12\a499\a963 & -75 & 639 & 401 & 238 & 1\a868 & 96\a817 & 69\\
101 & 12\a600\a767 & -82 & 683 & 428 & 255 & 3\a242 & 96\a201 & 66\\
102 & 14\a062\a459 & -74 & 634 & 398 & 236 & 4\a786 & 91\a409 & 15\\
103 & 14\a960\a879 & -78 & 660 & 414 & 246 & 1\a866 & 93\a774 & 47\\
104 & 15\a733\a191 & -85 & 704 & 441 & 263 & 626 & 99\a093 & 265\\
105 & 16\a777\a216 & 24 & 24 & 24 & 0 & 1\a810 & 99\a314 & 153\\
106 & 22\a441\a319 & -77 & 658 & 413 & 245 & 1\a867 & 93\a775 & 33\\
107 & 23\a599\a787 & -84 & 702 & 440 & 262 & 3\a240 & 96\a199 & 60\\
108 & 33\a554\a432 & 25 & 25 & 25 & 0 & 1\a811 & 99\a315 & 152\\
109 & 33\a661\a979 & -76 & 656 & 412 & 244 & 4\a784 & 91\a407 & 12\\
110 & 36\a791\a535 & -90 & 744 & 466 & 278 & 1\a853 & 99\a089 & 441\\
111 & 46\a564\a287 & -88 & 734 & 460 & 274 & 1\a855 & 99\a091 & 165\\
112 & 55\a187\a303 & -89 & 742 & 465 & 277 & 3\a235 & 96\a194 & 56\\
113 & 63\a728\a127 & -122 & 949 & 592 & 357 & 1\a821 & 99\a084 & 2\a450\\
114 & 67\a108\a864 & 26 & 26 & 26 & 0 & 1\a812 & 99\a316 & 145\\
115 & 69\a846\a431 & -87 & 732 & 459 & 273 & 3\a237 & 80\a543 & 27\\
116 & 86\a010\a015 & -97 & 797 & 499 & 298 & 1\a847 & 99\a086 & 241\\
117 & 95\a592\a191 & -121 & 947 & 591 & 356 & 1\a823 & 99\a085 & 413\\
118 & 96\a883\a183 & -99 & 810 & 507 & 303 & 4\a304 & 99\a079 & 135\\
119 & 103\a359\a483 & -91 & 761 & 477 & 284 & 6\a936 & 86\a202 & 27\\
120 & 104\a769\a647 & -86 & 730 & 458 & 272 & 3\a238 & 43\a869 & 5\\
121 & 105\a707\a199 & -94 & 779 & 488 & 291 & 1\a849 & 86\a201 & 36\\
122 & 112\a317\a531 & -93 & 774 & 485 & 289 & 11\a001 & 80\a537 & 21\\
123 & 126\a357\a223 & -92 & 769 & 482 & 287 & 11\a479 & 70\a903 & 7\\
124 & 129\a015\a023 & -96 & 795 & 498 & 297 & 1\a848 & 93\a756 & 27\\
125 & 134\a217\a728 & 27 & 27 & 27 & 0 & 1\a813 & 99\a317 & 142\\
126 & 143\a388\a287 & -120 & 945 & 590 & 355 & 1\a824 & 99\a064 & 262\\
127 & 145\a324\a775 & -98 & 808 & 506 & 302 & 4\a305 & 85\a065 & 14\\
128 & 155\a428\a635 & -95 & 790 & 495 & 295 & 11\a476 & 70\a900 & 5\\
129 & 156\a977\a263 & -112 & 896 & 560 & 336 & 1\a831 & 99\a072 & 279\\
130 & 179\a008\a815 & -106 & 860 & 538 & 322 & 1\a837 & 99\a073 & 93\\
131 & 215\a082\a431 & -119 & 943 & 589 & 354 & 1\a825 & 99\a060 & 128\\
132 & 235\a465\a895 & -111 & 894 & 559 & 335 & 4\a125 & 99\a068 & 57\\
133 & 254\a877\a787 & -103 & 845 & 529 & 316 & 1\a840 & 99\a074 & 50\\
134 & 268\a435\a456 & 28 & 28 & 28 & 0 & 1\a814 & 99\a318 & 139\\
135 & 268\a513\a223 & -105 & 858 & 537 & 321 & 1\a839 & 93\a747 & 22\\
136 & 282\a878\a127 & -107 & 871 & 545 & 326 & 3\a217 & 99\a070 & 27\\
137 & 286\a737\a511 & -102 & 840 & 526 & 314 & 1\a842 & 93\a750 & 15\\
138 & 322\a623\a647 & -118 & 941 & 588 & 353 & 1\a826 & 96\a776 & 84\\
139 & 353\a198\a843 & -110 & 892 & 558 & 334 & 4\a126 & 99\a069 & 29\\
140 & 369\a953\a007 & -100 & 830 & 520 & 310 & 13\a816 & 93\a751 & 10\\
141 & 397\a348\a699 & -109 & 887 & 555 & 332 & 4\a127 & 93\a743 & 26\\
142 & 402\a769\a835 & -104 & 856 & 536 & 320 & 43\a851 & 78\a787 & 3\\
143 & 430\a106\a267 & -101 & 838 & 525 & 313 & 13\a815 & 91\a382 & 6\\
144 & 447\a017\a287 & -108 & 882 & 552 & 330 & 4\a128 & 91\a375 & 6\\
145 & 483\a935\a471 & -117 & 939 & 587 & 352 & 1\a827 & 93\a735 & 50\\
146 & 536\a870\a912 & 29 & 29 & 29 & 0 & 1\a815 & 99\a319 & 136\\
147 & 670\a617\a279 & -124 & 986 & 616 & 370 & 1\a819 & 99\a054 & 244\\
148 & 725\a903\a207 & -116 & 937 & 586 & 351 & 1\a828 & 93\a736 & 35\\
149 & 1\a005\a925\a919 & -123 & 984 & 615 & 369 & 4\a113 & 96\a160 & 48\\
150 & 1\a073\a741\a824 & 30 & 30 & 30 & 0 & 1\a816 & 99\a320 & 135\\
151 & 1\a088\a854\a811 & -115 & 935 & 585 & 350 & 1\a829 & 93\a737 & 23\\
152 & 1\a224\a961\a663 & -114 & 930 & 582 & 348 & 1\a830 & 93\a738 & 21\\
153 & 1\a412\a987\a847 & -125 & 1\a000 & 625 & 375 & 1\a818 & 99\a052 & 135\\
154 & 1\a674\a652\a263 & -126 & 1\a008 & 630 & 378 & 1\a817 & 99\a051 & 133\\
155 & 1\a827\a397\a567 & -113 & 928 & 581 & 347 & 18\a955 & 91\a370 & 5\\
156 & 2\a147\a483\a648 & 31 & 31 & 31 & 0 & 3\a935 & 99\a321 & 133\\
157 & 2\a610\a744\a987 & -132 & 1\a050 & 656 & 394 & 4\a104 & 99\a047 & 446\\
158 & 2\a937\a088\a111 & -131 & 1\a045 & 653 & 392 & 4\a105 & 99\a048 & 124\\
159 & 4\a294\a967\a296 & 32 & 32 & 32 & 0 & 3\a936 & 99\a322 & 129\\
160 & 4\a405\a632\a167 & -130 & 1\a043 & 652 & 391 & 4\a106 & 99\a049 & 92\\
161 & 4\a578\a853\a915 & -137 & 1\a087 & 679 & 408 & 4\a099 & 99\a042 & 409\\
162 & 4\a890\a328\a815 & -144 & 1\a131 & 706 & 425 & 4\a092 & 99\a039 & 587\\
163 & 4\a956\a336\a199 & -129 & 1\a038 & 649 & 389 & 4\a107 & 99\a050 & 31\\
164 & 5\a151\a210\a655 & -136 & 1\a082 & 676 & 406 & 4\a100 & 99\a043 & 72\\
165 & 6\a189\a322\a407 & -142 & 1\a121 & 700 & 421 & 4\a094 & 99\a037 & 198\\
166 & 6\a272\a863\a003 & -127 & 1\a028 & 643 & 385 & 4\a109 & 93\a724 & 17\\
167 & 7\a335\a493\a223 & -143 & 1\a129 & 705 & 424 & 4\a093 & 96\a140 & 56\\
168 & 7\a434\a504\a283 & -128 & 1\a036 & 648 & 388 & 4\a108 & 78\a763 & 4\\
169 & 7\a726\a815\a983 & -135 & 1\a080 & 675 & 405 & 6\a892 & 99\a044 & 36\\
170 & 8\a589\a934\a592 & 33 & 33 & 33 & 0 & 3\a937 & 99\a323 & 124\\
171 & 9\a283\a983\a611 & -141 & 1\a119 & 699 & 420 & 4\a095 & 99\a038 & 70\\
172 & 10\a444\a481\a563 & -140 & 1\a114 & 696 & 418 & 4\a096 & 96\a754 & 46\\
173 & 11\a590\a223\a975 & -134 & 1\a078 & 674 & 404 & 8\a077 & 93\a718 & 26\\
174 & 11\a750\a041\a759 & -139 & 1\a109 & 693 & 416 & 4\a097 & 93\a713 & 36\\
175 & 12\a212\a032\a815 & -146 & 1\a153 & 720 & 433 & 4\a090 & 99\a032 & 210\\
176 & 12\a235\a060\a455 & -151 & 1\a184 & 739 & 445 & 4\a085 & 99\a028 & 381\\
177 & 13\a371\a194\a527 & -155 & 1\a210 & 755 & 455 & 4\a081 & 99\a029 & 404\\
178 & 14\a500\a812\a391 & -152 & 1\a192 & 744 & 448 & 4\a084 & 99\a025 & 90\\
179 & 16\a993\a923\a675 & -133 & 1\a076 & 673 & 403 & 18\a935 & 43\a822 & 2\\
180 & 17\a179\a869\a184 & 34 & 34 & 34 & 0 & 3\a938 & 99\a324 & 121\\
181 & 17\a625\a062\a639 & -138 & 1\a107 & 692 & 415 & 4\a098 & 91\a345 & 7\\
182 & 18\a318\a049\a223 & -145 & 1\a151 & 719 & 432 & 8\a066 & 91\a338 & 14\\
183 & 18\a352\a590\a683 & -150 & 1\a182 & 738 & 444 & 4\a086 & 93\a702 & 54\\
184 & 19\a298\a027\a167 & -147 & 1\a164 & 727 & 437 & 4\a089 & 99\a030 & 33\\
185 & 20\a056\a791\a791 & -154 & 1\a208 & 754 & 454 & 4\a082 & 96\a134 & 90\\
186 & 20\a646\a664\a519 & -149 & 1\a177 & 735 & 442 & 4\a087 & 93\a703 & 38\\
187 & 30\a085\a187\a687 & -153 & 1\a206 & 753 & 453 & 4\a083 & 96\a130 & 25\\
188 & 30\a969\a996\a779 & -148 & 1\a175 & 734 & 441 & 6\a879 & 91\a335 & 12\\
189 & 34\a359\a738\a368 & 35 & 35 & 35 & 0 & 3\a939 & 99\a325 & 121\\
190 & 68\a719\a476\a736 & 36 & 36 & 36 & 0 & 3\a940 & 99\a326 & 120\\
191 & 137\a438\a953\a472 & 37 & 37 & 37 & 0 & 3\a941 & 99\a327 & 120\\
192 & 158\a294\a678\a119 & -156 & 1\a242 & 776 & 466 & 4\a080 & 99\a021 & 119\\
193 & 166\a763\a117\a679 & -158 & 1\a255 & 784 & 471 & 4\a078 & 99\a020 & 199\\
194 & 202\a485\a402\a111 & -166 & 1\a307 & 816 & 491 & 4\a070 & 99\a018 & 504\\
195 & 219\a358\a063\a431 & -163 & 1\a289 & 805 & 484 & 4\a073 & 99\a016 & 177\\
196 & 250\a144\a676\a519 & -157 & 1\a253 & 783 & 470 & 4\a079 & 94\a622 & 22\\
197 & 254\a479\a316\a383 & -162 & 1\a284 & 802 & 482 & 4\a074 & 96\a732 & 63\\
198 & 263\a526\a902\a011 & -159 & 1\a266 & 791 & 475 & 6\a868 & 93\a692 & 37\\
199 & 274\a877\a906\a944 & 38 & 38 & 38 & 0 & 3\a942 & 99\a328 & 117\\
200 & 277\a625\a049\a031 & -161 & 1\a279 & 799 & 480 & 4\a075 & 93\a691 & 41\\
201 & 303\a728\a103\a167 & -165 & 1\a305 & 815 & 490 & 4\a071 & 96\a123 & 85\\
202 & 416\a437\a573\a547 & -160 & 1\a277 & 798 & 479 & 4\a076 & 91\a323 & 13\\
203 & 426\a635\a908\a975 & -167 & 1\a321 & 825 & 496 & 4\a069 & 99\a010 & 116\\
204 & 455\a592\a154\a751 & -164 & 1\a303 & 814 & 489 & 4\a072 & 96\a119 & 22\\
205 & 549\a755\a813\a888 & 39 & 39 & 39 & 0 & 3\a943 & 99\a329 & 115\\
206 & 674\a190\a078\a379 & -168 & 1\a332 & 832 & 500 & 4\a068 & 99\a009 & 114\\
207 & 989\a345\a275\a647 & -170 & 1\a348 & 842 & 506 & 4\a066 & 99\a008 & 190\\
208 & 1\a099\a511\a627\a776 & 40 & 40 & 40 & 0 & 3\a944 & 99\a330 & 115\\
209 & 1\a122\a382\a791\a663 & -171 & 1\a356 & 847 & 509 & 4\a065 & 99\a006 & 128\\
210 & 1\a402\a343\a409\a087 & -169 & 1\a346 & 841 & 505 & 4\a067 & 96\a114 & 24\\
211 & 1\a444\a338\a092\a271 & -179 & 1\a408 & 879 & 529 & 4\a057 & 99\a005 & 485\\
212 & 1\a577\a863\a182\a495 & -178 & 1\a403 & 876 & 527 & 4\a058 & 99\a001 & 132\\
213 & 2\a081\a751\a768\a559 & -183 & 1\a437 & 897 & 540 & 4\a053 & 98\a996 & 378\\
214 & 2\a156\a795\a915\a823 & -180 & 1\a419 & 886 & 533 & 4\a056 & 99\a003 & 83\\
215 & 2\a196\a688\a678\a639 & -175 & 1\a388 & 867 & 521 & 4\a061 & 99\a002 & 68\\
216 & 2\a199\a023\a255\a552 & 41 & 41 & 41 & 0 & 3\a945 & 99\a331 & 112\\
217 & 2\a345\a780\a341\a887 & -172 & 1\a370 & 856 & 514 & 8\a039 & 93\a679 & 23\\
218 & 2\a366\a794\a773\a743 & -177 & 1\a401 & 875 & 526 & 4\a059 & 96\a106 & 43\\
219 & 2\a459\a499\a360\a255 & -174 & 1\a383 & 864 & 519 & 4\a062 & 93\a678 & 25\\
220 & 2\a705\a079\a481\a455 & -181 & 1\a427 & 891 & 536 & 4\a055 & 96\a102 & 65\\
221 & 2\a780\a184\a108\a903 & -173 & 1\a378 & 861 & 517 & 29\a278 & 91\a310 & 6\\
222 & 3\a122\a627\a652\a839 & -182 & 1\a435 & 896 & 539 & 4\a054 & 96\a101 & 36\\
223 & 3\a499\a538\a751\a007 & -176 & 1\a399 & 874 & 525 & 6\a851 & 91\a307 & 11\\
224 & 3\a743\a559\a068\a799 & -200 & 1\a549 & 966 & 583 & 4\a036 & 98\a984 & 900\\
225 & 4\a398\a046\a511\a104 & 42 & 42 & 42 & 0 & 3\a946 & 99\a332 & 108\\
226 & 5\a615\a338\a603\a199 & -199 & 1\a547 & 965 & 582 & 4\a037 & 98\a985 & 217\\
227 & 6\a829\a081\a245\a855 & -190 & 1\a493 & 932 & 561 & 4\a046 & 98\a993 & 176\\
228 & 7\a116\a453\a622\a875 & -185 & 1\a462 & 913 & 549 & 4\a051 & 98\a992 & 46\\
229 & 7\a887\a663\a552\a367 & -201 & 1\a563 & 975 & 588 & 4\a035 & 98\a982 & 192\\
230 & 8\a006\a010\a325\a735 & -184 & 1\a457 & 910 & 547 & 4\a052 & 78\a707 & 6\\
231 & 8\a423\a007\a904\a799 & -198 & 1\a545 & 964 & 581 & 4\a038 & 98\a986 & 94\\
232 & 8\a796\a093\a022\a208 & 43 & 43 & 43 & 0 & 3\a947 & 99\a333 & 107\\
233 & 10\a243\a621\a868\a783 & -189 & 1\a491 & 931 & 560 & 4\a047 & 98\a990 & 37\\
234 & 10\a275\a047\a631\a871 & -196 & 1\a535 & 958 & 577 & 4\a040 & 96\a697 & 102\\
235 & 10\a791\a634\a561\a351 & -191 & 1\a504 & 939 & 565 & 10\a354 & 93\a660 & 31\\
236 & 12\a634\a511\a857\a199 & -197 & 1\a543 & 963 & 580 & 4\a039 & 91\a286 & 21\\
237 & 13\a711\a348\a536\a135 & -187 & 1\a481 & 925 & 556 & 4\a049 & 98\a991 & 24\\
238 & 14\a352\a719\a979\a967 & -186 & 1\a476 & 922 & 554 & 4\a050 & 91\a297 & 4\\
239 & 15\a365\a432\a803\a175 & -188 & 1\a489 & 930 & 559 & 4\a048 & 91\a295 & 5\\
240 & 15\a412\a571\a447\a807 & -195 & 1\a533 & 957 & 576 & 4\a041 & 93\a657 & 37\\
241 & 17\a592\a186\a044\a416 & 44 & 44 & 44 & 0 & 3\a948 & 99\a334 & 107\\
242 & 19\a536\a224\a150\a271 & -203 & 1\a585 & 989 & 596 & 4\a033 & 98\a975 & 189\\
243 & 21\a947\a424\a446\a791 & -192 & 1\a518 & 948 & 570 & 10\a353 & 93\a659 & 17\\
244 & 23\a118\a857\a171\a711 & -194 & 1\a531 & 956 & 575 & 6\a833 & 93\a658 & 21\\
245 & 26\a011\a762\a307\a307 & -193 & 1\a526 & 953 & 573 & 29\a258 & 91\a290 & 6\\
246 & 27\a667\a550\a250\a351 & -205 & 1\a601 & 999 & 602 & 4\a031 & 98\a973 & 188\\
247 & 29\a304\a336\a225\a407 & -202 & 1\a583 & 988 & 595 & 4\a034 & 96\a081 & 21\\
248 & 30\a540\a204\a941\a055 & -204 & 1\a596 & 996 & 600 & 4\a032 & 96\a079 & 32\\
249 & 35\a184\a372\a088\a832 & 45 & 45 & 45 & 0 & 3\a949 & 99\a335 & 105\\
250 & 38\a903\a934\a249\a727 & -207 & 1\a617 & 1\a009 & 608 & 4\a029 & 98\a971 & 175\\
251 & 48\a575\a069\a253\a735 & -210 & 1\a638 & 1\a022 & 616 & 4\a026 & 98\a969 & 234\\
252 & 51\a173\a735\a510\a107 & -212 & 1\a651 & 1\a030 & 621 & 4\a024 & 98\a966 & 203\\
253 & 56\a428\a430\a761\a599 & -211 & 1\a646 & 1\a027 & 619 & 4\a025 & 96\a072 & 35\\
254 & 58\a355\a901\a374\a591 & -206 & 1\a615 & 1\a008 & 607 & 4\a030 & 91\a277 & 14\\
255 & 60\a650\a353\a197\a163 & -213 & 1\a659 & 1\a035 & 624 & 4\a023 & 98\a964 & 114\\
256 & 70\a368\a744\a177\a664 & 46 & 46 & 46 & 0 & 3\a950 & 99\a336 & 104\\
257 & 72\a862\a603\a880\a603 & -209 & 1\a636 & 1\a021 & 615 & 4\a027 & 93\a643 & 37\\
258 & 79\a050\a344\a785\a455 & -208 & 1\a631 & 1\a018 & 613 & 4\a028 & 91\a275 & 13\\
259 & 100\a759\a293\a214\a567 & -238 & 1\a820 & 1\a134 & 686 & 3\a998 & 98\a960 & 1\a254\\
260 & 104\a797\a092\a792\a063 & -233 & 1\a789 & 1\a115 & 674 & 4\a003 & 98\a951 & 385\\
261 & 140\a737\a488\a355\a328 & 47 & 47 & 47 & 0 & 3\a951 & 99\a337 & 99\\
262 & 151\a138\a939\a821\a851 & -237 & 1\a818 & 1\a133 & 685 & 3\a999 & 98\a961 & 171\\
263 & 152\a210\a628\a740\a379 & -227 & 1\a756 & 1\a095 & 661 & 4\a009 & 98\a957 & 155\\
264 & 157\a195\a639\a188\a095 & -232 & 1\a787 & 1\a114 & 673 & 4\a004 & 94\a899 & 70\\
265 & 170\a031\a307\a299\a583 & -236 & 1\a813 & 1\a130 & 683 & 4\a000 & 98\a962 & 94\\
266 & 171\a236\a957\a332\a927 & -226 & 1\a751 & 1\a092 & 659 & 10\a868 & 98\a958 & 33\\
267 & 223\a656\a998\a090\a055 & -241 & 1\a847 & 1\a151 & 696 & 3\a995 & 98\a963 & 271\\
268 & 235\a793\a458\a782\a143 & -231 & 1\a785 & 1\a113 & 672 & 4\a012 & 93\a621 & 39\\
269 & 238\a102\a979\a392\a155 & -223 & 1\a736 & 1\a083 & 653 & 4\a013 & 98\a955 & 41\\
270 & 255\a046\a960\a949\a375 & -235 & 1\a811 & 1\a129 & 682 & 4\a001 & 98\a949 & 49\\
271 & 256\a855\a435\a999\a391 & -225 & 1\a749 & 1\a091 & 658 & 15\a005 & 93\a627 & 9\\
272 & 267\a865\a851\a816\a175 & -222 & 1\a731 & 1\a080 & 651 & 21\a690 & 93\a630 & 14\\
273 & 281\a474\a976\a710\a656 & 48 & 48 & 48 & 0 & 3\a952 & 99\a338 & 97\\
274 & 283\a065\a888\a207\a727 & -239 & 1\a837 & 1\a145 & 692 & 3\a997 & 95\a644 & 59\\
275 & 287\a372\a696\a319\a259 & -214 & 1\a682 & 1\a050 & 632 & 40\a449 & 93\a637 & 8\\
276 & 335\a485\a497\a135\a083 & -240 & 1\a845 & 1\a150 & 695 & 3\a996 & 94\a539 & 33\\
277 & 348\a608\a388\a085\a407 & -215 & 1\a690 & 1\a055 & 635 & 40\a448 & 93\a636 & 9\\
278 & 353\a690\a188\a173\a215 & -230 & 1\a783 & 1\a112 & 671 & 10\a864 & 93\a622 & 18\\
279 & 382\a570\a441\a424\a063 & -234 & 1\a809 & 1\a128 & 681 & 6\a793 & 91\a249 & 12\\
280 & 385\a283\a153\a999\a087 & -224 & 1\a747 & 1\a090 & 657 & 43\a731 & 43\a731 & 1\\
281 & 390\a534\a567\a227\a295 & -219 & 1\a716 & 1\a071 & 645 & 21\a692 & 93\a633 & 16\\
282 & 401\a798\a777\a724\a263 & -221 & 1\a729 & 1\a079 & 650 & 21\a691 & 93\a631 & 6\\
283 & 448\a249\a022\a907\a111 & -218 & 1\a711 & 1\a068 & 643 & 21\a694 & 93\a634 & 6\\
284 & 486\a441\a796\a344\a999 & -229 & 1\a781 & 1\a111 & 670 & 10\a865 & 93\a623 & 12\\
285 & 495\a078\a915\a855\a807 & -217 & 1\a706 & 1\a065 & 641 & 21\a695 & 93\a635 & 5\\
286 & 547\a195\a613\a074\a075 & -216 & 1\a701 & 1\a062 & 639 & 43\a739 & 43\a739 & 1\\
287 & 562\a949\a953\a421\a312 & 49 & 49 & 49 & 0 & 3\a953 & 99\a339 & 96\\
288 & 602\a698\a166\a586\a395 & -220 & 1\a727 & 1\a078 & 649 & 43\a735 & 43\a735 & 1\\
289 & 729\a662\a694\a517\a499 & -228 & 1\a779 & 1\a110 & 669 & 29\a223 & 91\a255 & 4\\
290 & 1\a125\a899\a906\a842\a624 & 50 & 50 & 50 & 0 & 3\a954 & 99\a340 & 96\\
291 & 2\a251\a799\a813\a685\a248 & 51 & 51 & 51 & 0 & 3\a955 & 99\a341 & 96\\
292 & 3\a586\a720\a916\a237\a671 & -244 & 1\a895 & 1\a182 & 713 & 3\a992 & 98\a935 & 199\\
293 & 4\a297\a278\a731\a580\a783 & -243 & 1\a890 & 1\a179 & 711 & 3\a993 & 95\a641 & 65\\
294 & 4\a320\a515\a538\a764\a287 & -245 & 1\a903 & 1\a187 & 716 & 3\a991 & 98\a932 & 97\\
295 & 4\a503\a599\a627\a370\a496 & 52 & 52 & 52 & 0 & 3\a956 & 99\a342 & 95\\
296 & 4\a834\a438\a573\a028\a383 & -242 & 1\a885 & 1\a176 & 709 & 3\a994 & 91\a241 & 19\\
297 & 4\a861\a718\a551\a722\a727 & -247 & 1\a916 & 1\a195 & 721 & 3\a989 & 98\a931 & 159\\
298 & 7\a292\a577\a827\a584\a091 & -246 & 1\a914 & 1\a194 & 720 & 3\a990 & 94\a533 & 29\\
299 & 7\a579\a309\a213\a675\a935 & -253 & 1\a958 & 1\a221 & 737 & 3\a983 & 98\a926 & 312\\
300 & 8\a925\a454\a992\a613\a935 & -251 & 1\a948 & 1\a215 & 733 & 3\a985 & 98\a928 & 121\\
301 & 9\a007\a199\a254\a740\a992 & 53 & 53 & 53 & 0 & 3\a957 & 99\a343 & 94\\
302 & 9\a105\a440\a872\a362\a271 & -249 & 1\a935 & 1\a207 & 728 & 3\a987 & 98\a929 & 67\\
303 & 9\a513\a257\a932\a545\a471 & -248 & 1\a930 & 1\a204 & 726 & 3\a988 & 91\a235 & 13\\
304 & 9\a899\a964\a669\a875\a943 & -250 & 1\a943 & 1\a212 & 731 & 3\a986 & 91\a233 & 19\\
305 & 11\a368\a963\a820\a513\a903 & -252 & 1\a956 & 1\a220 & 736 & 3\a984 & 94\a527 & 29\\
306 & 12\a769\a884\a180\a266\a527 & -265 & 2\a039 & 1\a271 & 768 & 3\a971 & 98\a919 & 525\\
307 & 13\a558\a820\a441\a222\a127 & -255 & 1\a977 & 1\a233 & 744 & 3\a981 & 98\a923 & 89\\
308 & 15\a969\a573\a322\a642\a299 & -254 & 1\a972 & 1\a230 & 742 & 3\a982 & 91\a229 & 14\\
309 & 16\a864\a320\a851\a547\a163 & -258 & 1\a998 & 1\a246 & 752 & 6\a769 & 98\a921 & 109\\
310 & 18\a014\a398\a509\a481\a984 & 54 & 54 & 54 & 0 & 3\a958 & 99\a344 & 92\\
311 & 18\a972\a360\a957\a990\a559 & -257 & 1\a993 & 1\a243 & 750 & 3\a979 & 93\a595 & 41\\
312 & 19\a154\a826\a270\a399\a791 & -264 & 2\a037 & 1\a270 & 767 & 3\a972 & 98\a915 & 106\\
313 & 27\a273\a180\a373\a284\a079 & -261 & 2\a022 & 1\a261 & 761 & 3\a975 & 98\a917 & 85\\
314 & 28\a458\a541\a436\a985\a839 & -256 & 1\a991 & 1\a242 & 749 & 3\a980 & 91\a227 & 9\\
315 & 28\a732\a239\a405\a599\a687 & -263 & 2\a035 & 1\a269 & 766 & 3\a973 & 95\a621 & 55\\
316 & 34\a517\a618\a909\a937\a663 & -259 & 2\a012 & 1\a255 & 757 & 3\a977 & 93\a592 & 31\\
317 & 36\a028\a797\a018\a963\a968 & 55 & 55 & 55 & 0 & 3\a959 & 99\a345 & 92\\
318 & 40\a909\a770\a559\a926\a119 & -260 & 2\a020 & 1\a260 & 760 & 3\a976 & 91\a223 & 12\\
319 & 43\a098\a359\a108\a399\a531 & -262 & 2\a033 & 1\a268 & 765 & 3\a974 & 91\a221 & 18\\
320 & 46\a785\a696\a846\a401\a151 & -271 & 2\a090 & 1\a303 & 787 & 3\a965 & 98\a908 & 299\\
321 & 52\a828\a737\a606\a966\a687 & -270 & 2\a085 & 1\a300 & 785 & 3\a966 & 98\a909 & 84\\
322 & 72\a057\a594\a037\a927\a936 & 56 & 56 & 56 & 0 & 3\a960 & 99\a346 & 91\\
323 & 79\a243\a106\a410\a450\a031 & -269 & 2\a083 & 1\a299 & 784 & 3\a967 & 98\a910 & 64\\
324 & 85\a036\a542\a156\a982\a887 & -266 & 2\a065 & 1\a288 & 777 & 3\a970 & 98\a911 & 36\\
325 & 104\a899\a295\a810\a901\a231 & -296 & 2\a254 & 1\a404 & 850 & 3\a961 & 98\a902 & 1\a107\\
326 & 118\a864\a659\a615\a675\a047 & -268 & 2\a081 & 1\a298 & 783 & 9\a423 & 80\a362 & 16\\
327 & 131\a436\a360\a962\a180\a463 & -272 & 2\a107 & 1\a314 & 793 & 3\a964 & 98\a905 & 39\\
328 & 144\a115\a188\a075\a855\a872 & 57 & 57 & 57 & 0 & 6\a013 & 99\a347 & 84\\
329 & 157\a348\a943\a716\a351\a847 & -295 & 2\a252 & 1\a403 & 849 & 3\a963 & 98\a903 & 218\\
330 & 162\a714\a511\a297\a434\a783 & -280 & 2\a159 & 1\a346 & 813 & 11\a304 & 98\a904 & 122\\
331 & 178\a296\a989\a423\a512\a571 & -267 & 2\a079 & 1\a297 & 782 & 43\a688 & 45\a608 & 2\\
332 & 190\a259\a568\a858\a878\a791 & -276 & 2\a136 & 1\a332 & 804 & 11\a295 & 93\a576 & 55\\
333 & 203\a172\a693\a893\a734\a335 & -273 & 2\a118 & 1\a321 & 797 & 10\a272 & 93\a578 & 14\\
334 & 236\a023\a415\a574\a527\a771 & -294 & 2\a250 & 1\a402 & 848 & 6\a045 & 98\a890 & 129\\
335 & 240\a797\a266\a837\a018\a471 & -274 & 2\a126 & 1\a326 & 800 & 11\a297 & 93\a577 & 15\\
336 & 244\a071\a766\a946\a152\a175 & -279 & 2\a157 & 1\a345 & 812 & 14\a951 & 98\a900 & 18\\
337 & 265\a526\a342\a521\a343\a743 & -293 & 2\a245 & 1\a399 & 846 & 6\a046 & 98\a891 & 82\\
338 & 275\a061\a764\a347\a852\a959 & -278 & 2\a152 & 1\a342 & 810 & 14\a952 & 93\a574 & 15\\
339 & 277\a152\a210\a816\a179\a199 & -288 & 2\a214 & 1\a380 & 834 & 6\a739 & 98\a896 & 103\\
340 & 285\a389\a353\a288\a318\a187 & -275 & 2\a134 & 1\a331 & 803 & 43\a680 & 91\a208 & 3\\
341 & 288\a230\a376\a151\a711\a744 & 58 & 58 & 58 & 0 & 6\a014 & 99\a348 & 83\\
342 & 308\a903\a330\a041\a223\a847 & -277 & 2\a147 & 1\a339 & 808 & 43\a678 & 70\a718 & 3\\
343 & 342\a838\a805\a696\a652\a711 & -281 & 2\a173 & 1\a355 & 818 & 14\a948 & 93\a570 & 17\\
344 & 398\a289\a513\a782\a015\a615 & -292 & 2\a243 & 1\a398 & 845 & 6\a735 & 98\a892 & 49\\
345 & 407\a039\a301\a558\a612\a711 & -282 & 2\a181 & 1\a360 & 821 & 16\a290 & 93\a569 & 18\\
346 & 415\a728\a316\a224\a268\a799 & -287 & 2\a212 & 1\a379 & 833 & 6\a740 & 93\a565 & 28\\
347 & 484\a213\a647\a044\a074\a527 & -283 & 2\a189 & 1\a365 & 824 & 14\a946 & 98\a894 & 16\\
348 & 509\a154\a959\a181\a631\a323 & -285 & 2\a202 & 1\a373 & 829 & 10\a260 & 98\a893 & 31\\
349 & 539\a483\a373\a894\a066\a267 & -297 & 2\a277 & 1\a419 & 858 & 6\a042 & 98\a880 & 93\\
350 & 571\a753\a422\a216\a761\a887 & -284 & 2\a197 & 1\a370 & 827 & 43\a671 & 91\a199 & 3\\
351 & 576\a460\a752\a303\a423\a488 & 59 & 59 & 59 & 0 & 6\a015 & 99\a349 & 83\\
352 & 583\a958\a567\a645\a612\a139 & -289 & 2\a228 & 1\a389 & 839 & 6\a738 & 93\a562 & 18\\
353 & 597\a434\a270\a673\a023\a423 & -291 & 2\a241 & 1\a397 & 844 & 6\a736 & 93\a561 & 27\\
354 & 623\a592\a474\a336\a403\a199 & -286 & 2\a210 & 1\a378 & 832 & 43\a669 & 91\a197 & 5\\
355 & 896\a151\a406\a009\a535\a135 & -290 & 2\a239 & 1\a396 & 843 & 6\a737 & 91\a193 & 10\\
356 & 1\a152\a921\a504\a606\a846\a976 & 60 & 60 & 60 & 0 & 6\a016 & 99\a350 & 82\\
357 & 1\a339\a302\a163\a616\a345\a727 & -304 & 2\a330 & 1\a452 & 878 & 6\a035 & 98\a879 & 299\\
358 & 1\a810\a127\a532\a127\a289\a191 & -299 & 2\a302 & 1\a435 & 867 & 6\a728 & 98\a878 & 84\\
359 & 1\a955\a485\a285\a853\a719\a291 & -298 & 2\a297 & 1\a432 & 865 & 6\a729 & 94\a481 & 18\\
360 & 2\a008\a953\a245\a424\a518\a591 & -303 & 2\a328 & 1\a451 & 877 & 6\a036 & 98\a876 & 70\\
361 & 2\a305\a843\a009\a213\a693\a952 & 61 & 61 & 61 & 0 & 6\a017 & 99\a351 & 81\\
362 & 2\a838\a518\a008\a028\a959\a903 & -300 & 2\a313 & 1\a442 & 871 & 6\a727 & 98\a877 & 35\\
363 & 3\a013\a429\a868\a136\a777\a887 & -302 & 2\a326 & 1\a450 & 876 & 6\a037 & 95\a582 & 43\\
364 & 4\a520\a144\a802\a205\a166\a831 & -301 & 2\a324 & 1\a449 & 875 & 6\a038 & 91\a182 & 13\\
365 & 4\a611\a686\a018\a427\a387\a904 & 62 & 62 & 62 & 0 & 6\a018 & 99\a352 & 81\\
366 & 5\a065\a931\a099\a926\a693\a735 & -307 & 2\a363 & 1\a473 & 890 & 6\a032 & 98\a872 & 170\\
367 & 5\a977\a996\a304\a343\a501\a855 & -311 & 2\a389 & 1\a489 & 900 & 6\a028 & 98\a868 & 220\\
368 & 6\a059\a555\a690\a720\a777\a455 & -306 & 2\a358 & 1\a470 & 888 & 6\a721 & 93\a546 & 34\\
369 & 8\a548\a758\a731\a126\a295\a679 & -305 & 2\a356 & 1\a469 & 887 & 6\a722 & 91\a178 & 13\\
370 & 8\a734\a757\a558\a713\a550\a847 & -310 & 2\a387 & 1\a488 & 899 & 6\a029 & 98\a869 & 55\\
371 & 9\a223\a372\a036\a854\a775\a808 & 63 & 63 & 63 & 0 & 6\a019 & 99\a353 & 78\\
372 & 9\a781\a262\a575\a275\a081\a247 & -316 & 2\a426 & 1\a512 & 914 & 6\a023 & 100\a000 & 243\\
373 & 10\a445\a127\a564\a514\a942\a719 & -313 & 2\a408 & 1\a501 & 907 & 6\a026 & 98\a865 & 86\\
374 & 12\a810\a773\a761\a259\a406\a015 & -309 & 2\a385 & 1\a487 & 898 & 6\a718 & 93\a543 & 25\\
375 & 14\a308\a513\a210\a082\a459\a755 & -308 & 2\a380 & 1\a484 & 896 & 6\a719 & 91\a175 & 8\\
376 & 14\a671\a893\a862\a912\a621\a871 & -315 & 2\a424 & 1\a511 & 913 & 6\a024 & 95\a569 & 55\\
377 & 14\a727\a207\a461\a063\a895\a711 & -318 & 2\a442 & 1\a522 & 920 & 6\a021 & 99\a998 & 137\\
378 & 15\a667\a691\a346\a772\a414\a079 & -312 & 2\a406 & 1\a500 & 906 & 6\a715 & 91\a171 & 10\\
379 & 18\a446\a744\a073\a709\a551\a616 & 64 & 64 & 64 & 0 & 6\a020 & 99\a354 & 78\\
380 & 22\a007\a840\a794\a368\a932\a807 & -314 & 2\a422 & 1\a510 & 912 & 6\a713 & 91\a169 & 10\\
381 & 22\a090\a811\a191\a595\a843\a567 & -317 & 2\a440 & 1\a521 & 919 & 6\a022 & 99\a999 & 23\\
382 & 28\a019\a077\a177\a231\a758\a495 & -319 & 2\a456 & 1\a531 & 925 & 6\a708 & 99\a997 & 77\\
383 & 36\a893\a488\a147\a419\a103\a232 & 65 & 65 & 65 & 0 & 6\a559 & 99\a355 & 77\\
384 & 46\a645\a791\a847\a966\a786\a687 & -322 & 2\a480 & 1\a546 & 934 & 6\a705 & 99\a994 & 163\\
\end{longtable}

%% file: main.bbl
\begin{thebibliography}{99}

\bibitem{FrinkleEtAl2025}
K. Frinkle, S. Rowland, J. Pack, M. Gordon, J. Eskue, S. Egbe, and M. Morris,
``Computing streaks of consecutive numbers with the same Collatz height,''
\emph{The Journal of Supercomputing} 81 (2025), Article 1338,
doi:10.1007/s11227-025-07820-8.

\bibitem{Ticker2026}
K. Frinkle, N. Soundararajan, K. Williams, S. Egbe, and J. Rich,
\emph{Coalescence Classes, Ticker Tapes, and Collatz Streaks},
unpublished working manuscript, November 2026.

\bibitem{Gao1993}
G.-G. Gao,
``On consecutive numbers of the same height in the Collatz problem,''
\emph{Discrete Mathematics} 112 (1993), 261--267,
doi:10.1016/0012-365X(93)90240-T.

\bibitem{Garner1985}
L. E. Garner,
``On heights in the Collatz $3n+1$ problem,''
\emph{Discrete Mathematics} 55 (1985), 57--64,
doi:10.1016/S0012-365X(85)80020-0.

\bibitem{LaDue2018}
M. D. LaDue,
``Clusters of Integers with Equal Total Stopping Times in the $3x+1$ Problem,''
\emph{The Fibonacci Quarterly} 56 (2018), 156--162; arXiv:1709.02979.

\bibitem{Lagarias1985}
J. C. Lagarias,
``The $3x+1$ problem and its generalizations,''
\emph{The American Mathematical Monthly} 92 (1985), 3--23.

\bibitem{Lagarias2021}
J. C. Lagarias,
``The $3x+1$ Problem: An Overview,'' arXiv:2111.02635 (2021).

\bibitem{NikzadFrinkleBagherzadeh2026}
B. Nikzad, K. Frinkle, and F. Bagherzadeh,
``On Bounds for Reciprocal Sums and Residues in Collatz Orbits, and Their Consequences,''
preprint (2026), \url{https://hexagonmath.org/pdf/2611.00033v1}.

\bibitem{SaidDuranGao2026}
O. J. Said Duran,
\emph{Consecutive integers coalesce with density one under the Collatz map: a formally verified proof of a conjecture of Gao},
preprint, version 1, September 27, 2026,
\url{https://doi.org/10.5281/zenodo.23003524}.

\bibitem{SaidDuranGarner2026}
O. J. Said Duran,
\emph{Arbitrarily long runs of consecutive integers with the same Collatz height},
preprint, version 1, September 27, 2026,
\url{https://doi.org/10.5281/zenodo.23003526}.

\bibitem{SaidDuranWu2026}
O. J. Said Duran,
\emph{On two conjectures of Wu on consecutive integers of the same height in the Collatz problem},
preprint, version 1, September 27, 2026,
\url{https://doi.org/10.5281/zenodo.23003528}.

\bibitem{OEISA277109}
OEIS Foundation Inc.,
\emph{The On-Line Encyclopedia of Integer Sequences}, Sequence A277109,
\url{https://oeis.org/A277109}, accessed November 2026.

\bibitem{Roosendaal2026}
E. Roosendaal,
``On the $3x+1$ Problem,'' web resource,
\url{https://www.ericr.nl/wondrous/}, accessed November 2026.

\bibitem{Scollo2008}
G. Scollo,
``Looking for Class Records in the $3x+1$ Problem by means of the COMETA Grid Infrastructure,''
in R. Barbera (ed.), \emph{Proceedings of GRID Open Days at the University of Palermo},
Consorzio COMETA (2008), 255--263.

\bibitem{Terras1976}
R. Terras,
``A stopping time problem on the positive integers,''
\emph{Acta Arithmetica} 30 (1976), 241--252.

\end{thebibliography}
